\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[textwidth=158mm,textheight=243mm,centering]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{booktabs,microtype,needspace,array,tabularx,graphicx}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning,fit,decorations.pathreplacing}
\usepackage{xurl,etoolbox,float,fancyvrb}
\usepackage[bookmarksnumbered=true,pdfstartview=FitH,colorlinks=true,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue]{hyperref}
\usepackage{bookmark}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{maintheorem}{Theorem}
\renewcommand{\themaintheorem}{\Alph{maintheorem}}
\theoremstyle{definition}

\theoremstyle{remark}

\microtypesetup{expansion=false}
\allowdisplaybreaks[2]

\theoremstyle{definition}
\newtheorem{research}{Question}
\AtBeginEnvironment{research}{\Needspace{5\baselineskip}}
\AtBeginEnvironment{theorem}{\Needspace{5\baselineskip}}
\AtBeginEnvironment{maintheorem}{\Needspace{6\baselineskip}}
\AtBeginEnvironment{lemma}{\Needspace{4\baselineskip}}
\AtBeginEnvironment{proposition}{\Needspace{4\baselineskip}}
\AtBeginEnvironment{corollary}{\Needspace{4\baselineskip}}
\AtBeginEnvironment{proof}{\Needspace{3\baselineskip}}
\newcommand{\piece}[3]{%
  \par\Needspace{14\baselineskip}
  \setcounter{section}{0}\setcounter{subsection}{0}\setcounter{maintheorem}{0}%
  \setcounter{figure}{0}\setcounter{table}{0}%
  \renewcommand{\thesection}{#1.\arabic{section}}%
  \renewcommand{\theHsection}{#1.\arabic{section}}%
  \renewcommand{\theHequation}{\theHsection.\arabic{equation}}%
  \renewcommand{\theHtheorem}{\theHsection.\arabic{theorem}}%
  \renewcommand{\themaintheorem}{#1.\Alph{maintheorem}}%
  \renewcommand{\theHmaintheorem}{#1.\arabic{maintheorem}}%
  \renewcommand{\thefigure}{#1.\arabic{figure}}%
  \renewcommand{\theHfigure}{#1.\arabic{figure}}%
  \renewcommand{\thetable}{#1.\arabic{table}}%
  \renewcommand{\theHtable}{#1.\arabic{table}}%
  \phantomsection\label{part:#3}\pdfbookmark[0]{#1. #2}{unit#3}%
  \begin{center}\large\bfseries #1. #2\end{center}\par\nobreak}
\providecommand{\theHmaintheorem}{}
\providecommand{\theHtheorem}{}
\providecommand{\theHtable}{}
\providecommand{\theHfigure}{}
\hypersetup{pdfauthor={Eren Ercan},pdftitle={Integral inverses in sofic group rings and sharp bounds for free determinants}}
\title[Integral inverses in sofic group rings]{Integral inverses in sofic group rings and sharp bounds for free determinants}
\author{Eren Ercan}
\email{eren321@gmail.com}
\begin{document}
\begin{abstract}
For a countable sofic group adjoin to its integral group ring the entries of inverses of integral matrices of determinant one. The resulting ring meets tracial $L^1$ exactly in the integral group ring. The exponent is sharp. Over free groups we give a sharp lower bound on the entire regularized determinant and on the spectral mass near zero.

For integral affine pencils with at most two coefficient matrices of rank greater than one, the positive determinants below $\sqrt{61/45}$ are precisely the one-variable integer Mahler measures and their multiples by $2/\sqrt3$ in that interval. With at most one exceptional coefficient the only values there are $1$ and $2/\sqrt3$. We allow arbitrarily many high-rank coefficients with a block structure. Every complex affine pencil admits a minimal rank-one splitting preserving the determinant for every partition within each coefficient.
\end{abstract}
\maketitle
For an injective square integral matrix $P$ of determinant one, let $N_P(s)$ count its singular spectrum in $(0,s]$ with the group trace and ordinary matrix trace. Over a countable sofic group,
\[
 P^{-1}\in M_b(\mathbb ZG)
 \quad\Longleftrightarrow\quad
 \int_0^1 N_P(s)\,\frac{ds}{s^2}<\infty .
\]
Indeed Tonelli identifies the integral with the trace of $(|P|^{-1}-I)_+$. Apply Corollary~\ref{p45:inverse} in one direction and boundedness in the other. Over free groups, failure of integral invertibility forces $\liminf_{s\downarrow0}N_P(s)/s\ge1/\pi$ by Theorem~\ref{p44:spectral}.

\par\medskip
\noindent\begin{minipage}{\linewidth}
\small\renewcommand{\arraystretch}{1.08}
\begin{tabularx}{\linewidth}{@{}r>{\raggedright\arraybackslash}Xr@{}}
\toprule
I. & \hyperref[part:44]{The determinant inequality and the first two gaps} & \pageref{part:44}\\
II. & \hyperref[part:45]{Integrability in sofic group rings} & \pageref{part:45}\\
III. & \hyperref[part:41]{Rank-one decompositions and descent to Mahler measure} & \pageref{part:41}\\
\bottomrule
\end{tabularx}
\end{minipage}\par\medskip

\begingroup
\piece{I}{The determinant inequality and the first two gaps}{44}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\E}{\mathbb E}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\pf}[1]{\leavevmode\phantomsection\label{p44:proof:#1}\ignorespaces}
\newcommand{\go}[1]{\ref{p44:#1}, \hyperref[p44:proof:#1]{proof on p.~\pageref*{p44:proof:#1}}}
\newcommand{\D}{\Delta}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\vol}{\operatorname{vol}}
\newcommand{\kk}{\mathcal K}
\newcommand{\LL}{\mathcal L}
\newcommand{\FF}{\mathbb F}
\section{An integral test for an unbounded quotient}\label{p44:sec1}
Let $G$ be a countable group. Use $\tau$ for its canonical trace and $\mathcal T=\Tr\otimes\tau$ on matrices, with ordinary matrix trace. Write
\[
 \D(A)=\exp\mathcal T\log|A|
\]
for a square matrix, including its kernel, so that $\D(A)=0$ if the kernel has positive trace. A matrix over $\Z G$ is integral. If $P$ is integral, square and injective we consider
\begin{equation}\label{p44:data}
           x=d-cP^{-1}b,\qquad
          \mathcal H_x(t)=\D(P)^2\D(1+t x^*x),\qquad t>0,
\end{equation}
where the column $b$, row $c$ and scalar $d$ are integral. An empty $P$ has determinant one. The inverse is taken in the affiliated operators. The function $\mathcal H_x$ includes the specified denominator.

\begin{maintheorem}\label{p44:moment}
Let $G$ be a free group. If $x\notin\Z G$, then
\begin{equation}\label{p44:curve}
          \mathcal H_x(t)\ge L(t):=\frac{2+t+\sqrt{t^2+4t}}2
                                 \qquad(t>0).
\end{equation}
Equality for every $t$ occurs for $x=(1-g)^{-1}$ with $P=1-g$, $g\ne1$. In particular, if $\D(P)=1$ then
\[
                   \tau(|x|)<\infty\quad\Longrightarrow\quad x\in\Z G .
\]
\end{maintheorem}

The inequality holds more generally whenever $G$ admits homomorphisms to amenable bi-ordered groups eventually separating every nonidentity element. This includes residually torsion-free nilpotent groups by taking finite products of separating quotients. We use the same hypothesis below except where the free group is specified. A bi-order is a total order invariant under multiplication on both sides.

\begin{maintheorem}\label{p44:spectral}
If $\D(P)=1$ and $P$ has no inverse over $\Z G$, then
\[
       \D(P^*P+tI)\ge L(t),\qquad
       \limsup_{s\downarrow0}\frac{\mathcal T(1_{(0,s]}(|P|))}{s}
                        \ge\frac1\pi .
\]
For a free group the quotient in the limit has a limit in $[1/\pi,\infty]$. The constant is sharp. In particular a Novikov--Shubin invariant greater than one forces integral invertibility.
\end{maintheorem}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[>=Stealth,thick,font=\small]
\foreach \x/\i in {0/1,2/2,4/3,6/4,8/5}{
\node[draw=MidnightBlue,fill=MidnightBlue!5,minimum width=12mm,minimum height=7mm] (a\i) at (\x,1.8) {$a_{\i}$};
\node[draw=teal,fill=teal!6,minimum width=12mm,minimum height=7mm] (b\i) at (\x,0) {$w_{\i}$};
\draw[->,MidnightBlue] (a\i)--(b\i);
}
\foreach \i in {2,...,5}{\draw[->,BrickRed] (a1.south east)--(b\i.north west);}
\draw[->,BrickRed] (a3.south east)--(b5.north);
\node[right] at (8.8,1.8) {$g_1<\cdots<g_5$};
\node[right] at (8.8,0) {$w_i=(xv)_{g_i}$};
\node[below] at (4,-.6) {$\displaystyle w_i=a_i+\sum_{j<i}a_j v_{g_j^{-1}g_i},\qquad v_1=1$};
\end{tikzpicture}
\caption{The first nonzero coefficients in the ordered series of $x$. The red arrows show selected terms from earlier coefficients. For each fixed source $j$ the offsets $g_j^{-1}g_i$ are distinct. Weighting the targets geometrically bounds all contributions from that source by the same norm of the tail of $v$. This gives the square root in \eqref{p44:curve}.}\label{p44:diag}
\end{figure}

\begin{center}
\small\renewcommand{\arraystretch}{1.16}
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.32\linewidth}>{\raggedright\arraybackslash}X@{}}
\toprule
\textbf{Subject}&\textbf{Result and proof}\\\midrule
Integrality&Theorems~\go{moment} and \go{spectral}. Corollary~\go{tail} gives the tail of each quotient.\\
Small determinants&Theorem~\go{letter} and Corollary~\go{pencils} allow arbitrary matrix size.\\
Two-coordinate kernels&Theorem~\go{graph} determines the possible graphs below $\sqrt{17/6}$.\\
Ordered coefficients&Lemmas~\go{volume}, \go{series} and \go{gap} give the lower bounds.\\
\bottomrule
\end{tabularx}
\end{center}
\smallskip

\section{A new free generator}\label{p44:sec2}
Put $\kappa=2/\sqrt3$ and $\eta=\sqrt{61/45}$. Write $\mathcal D(G)$ for the set of positive determinants of integral square matrices over $G$. The scalar problem for $\Z$ is the classical Lehmer problem. L\"uck \cite[Definition 3.2]{b44-luck} distinguishes the constants for group matrices of different shapes. Ben Aribi \cite[Theorem 2.3 and Corollary 2.5]{b44-ba} obtained $\D(1+u+v)=\kappa$ for free generators, giving an upper bound for the free group constants.

\begin{maintheorem}\label{p44:letter}
Over $G*\langle u\rangle$ take $A+buc$ with $A$ square and $A,b,c$ integral over $G$. If its determinant belongs to $(0,\eta)$ then it lies in
\[
                        \mathcal D(G)\ \cup\ \kappa\mathcal D(G).
\]
For nontrivial $G$ both sets are realized, after intersection with the interval. When $A$ is injective and the determinant is below $\eta$, the scalar $cA^{-1}b$ is zero, a signed group element, a sum of two signed distinct group elements, or the inverse of such a sum.
\end{maintheorem}

\begin{corollary}\label{p44:pencils}
Consider rectangular integral affine pencils $A_0+\sum_{i=1}^d A_i u_i$ in free generators. Use $D^+$ for the determinant omitting the kernel. Count the constant coefficient among the slots. With at most one slot of rank greater than one, the set of $D^+$ values below $\eta$ is $\{1,\kappa\}$ over all sizes and alphabets. With at most two such slots the set below $\eta$ is
\[
          (\mathcal M\cup\kappa\mathcal M)\cap(0,\eta),
\]
where $\mathcal M$ consists of the Mahler measures of nonzero one-variable integer polynomials.
\end{corollary}

We also obtain a statement with no restriction on the number of occurrences of a generator. Call a coordinate of a projection active if its diagonal entry is neither zero nor the identity. Otherwise the projection splits off that coordinate.

\begin{maintheorem}\label{p44:graph}
For an integral rectangular matrix over $G$ with $(D^+)^2<17/6$, suppose that the kernel or the closed range projection has an active coordinate. Up to coordinate permutations and taking adjoints the matrix, with zero rows and columns removed, is $[P\ b]$ with $P$ square injective. Exactly one entry $x$ of $P^{-1}b$ is nonzero, and it can be taken to be a signed group element or a sum of two signed distinct group elements. The corresponding values are
\[
               D^+=\sqrt2\,\D(P)
               \quad\text{or}\quad
               D^+=\frac{1+\sqrt5}{2}\,\D(P),
\]
respectively. Both factors occur for nontrivial $G$. Thus the active projection is supported on two coordinates and is the graph projection of $-x$ in the appropriate order.
\end{maintheorem}

Theorems~\ref{p44:letter} and \ref{p44:graph} use the same comparison at two weights. We give details since the division ring expansion and the affiliated inverse can have quite different coefficients.
\section{Ordered coefficients and finite volumes}\label{p44:sec3}

\subsection*{Ranks and determinants}
We give the approximation facts used below. Replace each target of a separating sequence by the image of $G$. Free groups admit such a sequence by the Magnus expansion. Indeed map the generators to $1+X_i$ in noncommuting integer series truncated after degree $n$. The group of these units with constant term one is nilpotent by the degree filtration and bi-ordered by comparing the first differing coefficient in degree and then lexicographic order. For a reduced word in $l$ successive nonzero syllables the coefficient of the word using one variable from each syllable is the product of the exponents. Adjacent variables differ, so no other choice gives this term. One can restrict throughout to finitely many generators.

First let $G$ itself be amenable and bi-ordered. In the Malcev--Neumann division ring of rational series with well-ordered support \cite[Definition 2.29]{b44-kie}, the group ring $\mathbb QG$ has an Ore field of fractions. Indeed two nonzero elements have a common right multiple by taking unknown right factors supported on a large left F{\o}lner set $F$. The combined image has dimension at most $|EF|<2|F|$ for the fixed union $E$ of the supports. Neither factor alone has a kernel. The left argument follows by involution.

For a matrix over $\mathbb QG$ the rank over the field of fractions is its von Neumann rank. For nonzero scalar $a$ the restrictions to inputs supported on $F$ are injective, by the leading term. If $a$ is integral, the square of each restricted volume is a positive integer by the Gram determinant. The normalized Gram laws converge in moments to that of $a^*a$ by the F{\o}lner condition. Upper semicontinuity of the log integral on a common bounded interval gives $\D(a)\ge1$. Clearing integers therefore embeds the field of fractions into the affiliated operators. Gaussian elimination there preserves rank, proving the assertion. More explicitly the right module image over the affiliated algebra is the module of the range projection by polar decomposition and inversion on the support. An invertible change preserves its dimension, since a module isomorphism between projections gives a partial isometry between them.

For a rectangular integral matrix of rank $r$, its restrictions have rank $r|F|+o(|F|)$. A full minor of order $r$ gives the lower bound. For the upper bound use independent rows as coordinates on its image over the field. Their outputs are supported on $EF$ for a fixed finite $E$. The product of nonzero singular values of each restriction is at least one by the integer Gram polynomial. Give the logarithm value zero at zero. This upper semicontinuous function, bounded above on a fixed compact interval, gives $D^+\ge1$ in the limit.

For a general separating sequence the group matrices converge in moments to their originals. The integer ranks in the approximations converge and hence stabilize. Indeed $D^+\ge1$ and the common norm bound give mass $O(1/|\log\epsilon|)$ in $(0,\epsilon]$ uniformly. This proves convergence of the masses at zero. The same upper semicontinuity gives $D^+\ge1$ for $G$. These arguments apply to any fixed finite list of integral matrices and require no determinant approximation assertion.

All affiliated inverses of the full integral matrices used below have integrable positive logarithm. We use the algebra and determinant rules of Haagerup and Schultz \cite[Propositions 2.5 and 2.6]{b44-hs}. In particular a triangular shear has determinant one by conjugacy to its inverse and its square. Put
\[
    R=[P\ b],\qquad e=[0\ 1],\qquad q=[c\ d],\qquad
    P'=\binom Rq .
\]
Here and below $\binom Rq$ means the matrix obtained by stacking the rows. If $x\ne0$, $P'$ is injective. Indeed its rank is the order of $P$ plus the rank of $x$, which must be an integer. Moreover $\D(P')=\D(P)\D(x)$. Exchanging $e,q$ as last rows replaces $x$ by $x^{-1}$ in the relation on $\ker R$ and interchanges the two weights.

For $\alpha,\beta>0$ write
\[
     H(\alpha,\beta)=\D(P)^2\D(\alpha+\beta x^*x).
\]
It is homogeneous in the weights. We have
\begin{equation}\label{p44:reg}
  H(\alpha,\beta)=\lim_{a\to\infty} a^{-m}
       \D(aR^*R+\alpha e^*e+\beta q^*q),\qquad m=\operatorname{ord}P .
\end{equation}
Indeed change variables to $R f,e f$ by the invertible triangular block matrix $\binom Re$ of determinant $\D(P)$. In these variables $q$ becomes $[cP^{-1},x]$. Scale the first $m$ variables by $a^{-1/2}$. The determinant left after extracting the factor $\D(P)^2$ is
\[
       \alpha\,\D(1+\beta a^{-1}cP^{-1}(cP^{-1})^*
                                   +\beta\alpha^{-1}xx^*).
\]
This uses the equality of the positive singular spectra of a row and its adjoint. The logarithmic integrals decrease to the asserted limit by convergence in measure and domination of singular numbers at $a=1$.

\begin{lemma}\label{p44:volume}
Suppose $G$ is amenable and bi-ordered. Regard $x$ as an ordered series. Then
\begin{equation}\label{p44:vol}
 H(\alpha,\beta)\ \ge\
 \inf_v\big(\alpha\|v\|_2^2+\beta\|xv\|_2^2\big),
\end{equation}
where $v$ and $xv$ have finite support, $v$ has initial group element $1$ and coefficient one there. Real coefficients are allowed in $v$. If any of the first finitely many coefficients of $x$ is not integral, $\D(P)\ge2$.
\end{lemma}
\begin{proof}\pf{volume}
Restrict all inputs to $F$. Among the output rows of $R$ choose a maximal independent family. It has size $r=m|F|+o(|F|)$ since $P$ is injective. On their common kernel $U$ of dimension $k=(m+1)|F|-r$, the last coordinate $v=e f$ determines the input, and $q f=xv$ as an identity of ordered series, by solving over the Ore field. This holds first for rational vectors, then for real vectors by a rational basis of $U$.

Choose pivot positions $g_1<\cdots<g_k$ in the functions $v$ on $F$ by retaining the first independent evaluation rows. Append these $k$ rows of $e$ to the selected rows of $R$ to give a square integer matrix $M$. It has $|\det M|\ge1$. In its coordinates the last $k$ unit inputs give vectors of $U$ whose last coordinates start at $g_j$ with coefficient one. Restricting the Gram determinant on the right of \eqref{p44:reg} to the chosen $R$ rows while retaining both other outputs gives the lower bound
\[
           |\det M|^2 a^r\det(B_U^*B_U),\qquad
                  B_U=\left.\binom{\sqrt\alpha\,e}{\sqrt\beta\,q}\right|_U
\]
where $B_U$ uses those $k$ coordinates. Indeed retain in Cauchy--Binet every minor using all the chosen $R$ rows. Orthogonalize the remaining $k$ columns in reverse pivot order. Adding later columns preserves the initial coefficient of the last input coordinate. Right translation by $g_j^{-1}$ preserves both norms and brings that initial group element to $1$. Every squared distance is therefore at least the infimum in \eqref{p44:vol}. Take $|F|$th roots. The finite Gram log determinants have upper limit bounded by the infinite one after normalization, by moment convergence and truncation. Now use $k/|F|\to1$ and \eqref{p44:reg}.

For the last assertion subtract the earlier integral terms of $x$ times $e$ from $q$. If the first remaining coefficient is $a_0/b_0$ in lowest terms at $h$, replace all appended rows by the evaluations of this modified $q$ at $hg_j$. The ratio of determinants is $(a_0/b_0)^k$ by triangularity on $U$. The new matrix is integral, so $b_0^k$ divides $\det M$. The square of the volume of $\binom Re$ on $F$ is at least $|\det M|^2$ by Cauchy--Binet. Taking roots and passing to the limit gives $\D(P)\ge b_0$.
\end{proof}

The same proof works for the exchanged rows. The new input on $U$ is $q f$, supported in $EF$ instead of $F$, and the square completion is $P'$. Alternatively multiply $P'$ and append $e$ as the new test. Left multiplication of either scalar output by a signed group element preserves its norm and the determinant of the corresponding completion.
\section{The sharp curve}\label{p44:sec4}
\begin{lemma}\label{p44:series}
In the setting of Lemma~\ref{p44:volume} suppose the first $n$ nonzero coefficients of the ordered series for $x$ are integral. For $0<r<1$ and $t>0$,
\begin{equation}\label{p44:rho}
 \mathcal H_x(t)\ge
 1+\frac{1-r^2}{r^2+(1-r^{2n})(1-r)^2/(t(1-r^n)^2)} .
\end{equation}
\end{lemma}
\begin{proof}\pf{series}
Write $a_i$ for these coefficients at $g_i$ in increasing order. In \eqref{p44:vol} write $w=xv$, $z=v-\delta_1$, and use the coefficient identity in Figure~\ref{p44:diag}. No later coefficient enters since $v$ is supported on elements at least $1$. With $A=\sum_{i=1}^n r^{i-1}|a_i|$, the triangle inequality gives
\[
 A\le \sqrt{\frac{1-r^{2n}}{1-r^2}}\|w\|_2+
             \frac{r A}{\sqrt{1-r^2}}\|z\|_2 .
\]
Indeed for each $j$ the sum over $i>j$ of $r^{i-1}|z_{g_j^{-1}g_i}|$ is at most $r^j\|z\|_2/\sqrt{1-r^2}$. Use $A\ge(1-r^n)/(1-r)$ and Cauchy--Schwarz on $\|z\|_2^2+t\|w\|_2^2$.
\end{proof}

\begin{lemma}\label{p44:pass}
For a separating sequence write a subscript $n$ for the evaluated data. Then
\[
                    H(\alpha,\beta)\ge\limsup_n H_n(\alpha,\beta).
\]
If on a subsequence $x_n$ are integral polynomials of bounded support cardinality, then $x$ is an integral polynomial. In that case the polynomials on the subsequence eventually agree with the image of $x$.
\end{lemma}
\begin{proof}\pf{pass}
In \eqref{p44:reg} the normalized determinant decreases in $a$. For fixed $a$ it is upper semicontinuous under moment convergence. Take the infimum after passing to the upper limit.

For every fixed group polynomial $f$, the singular laws of $x_n-f_n$ converge weakly to that of $x-f$. Indeed replace $P^{-1}$ by $\psi_\epsilon(P^*P)P^*$ with a continuous function equal to $1/t$ above $\epsilon$. This gives convergence by polynomial approximation. Undoing the replacement changes distribution functions by at most the trace of the spectral projection of $P^*P$ below $\epsilon$, and likewise in the approximations. This follows from the dimension formula by intersecting a spectral subspace with the kernel of the change. The errors vanish as $\epsilon\downarrow0$ by injectivity and moment convergence.

If $x_n$ has at most $k$ terms then $\|x_n\|\le\sqrt k\|x_n\|_2$, so tightness of its singular laws gives a uniform norm bound. Indeed at least $1/(2k)$ of the mass lies above $\|x_n\|_2/2$ for a nonzero such polynomial. Thus $x$ is bounded and $\|x_n-f_n\|_2\to\|x-f\|_2$ for every fixed $f$. Choose $f$ with error below $1/4$. For large $n$ every nonzero coefficient of $x_n$ lies in the image of the support of $f$ and is uniquely determined by rounding there. The images of these finitely many sites are distinct. Testing with the lifted integer polynomial itself proves the claim.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{p44:moment}]\pf{moment}
For a nonzero quotient the inequality
\[
                H(\alpha,\beta)\ge\alpha\D(P)^2+\beta\D(P')^2
\]
follows by applying Jensen to the convex function $\log(\alpha+\beta e^v)$ with $v=\log|x|^2$ in spectral calculus. Hence if $\D(P)\ge2$ then $\mathcal H_x(t)\ge4+t>L(t)$.

If $x$ is not integral, fix $n$ and apply the preceding lemmas to the amenable images. Eventually the quotient is nonzero by rank stabilization. Either the denominator determinant is at least two, or the first $n$ coefficients are integral and present, since a shorter integral polynomial on a subsequence would contradict Lemma~\ref{p44:pass}. Thus we may use the smaller of $4+t$ and the right side of \eqref{p44:rho}. Pass to the limit of the images, then let $n$ tend to infinity. Choose the root $0<r<1$ of $(1-r)^2=tr$. The resulting bound is $1/r=L(t)$.

For $x=(1-g)^{-1}$ the spectral law of $g$ is Haar since the group is torsion-free. The circle mean of $\log|1-z|$ is zero, and $|1-z|^2+t=r^{-1}|1-rz|^2$. This proves equality. If $\tau|x|<\infty$ then
\[
            \tau\log(1+t|x|^2)=o(\sqrt t)
\]
by dominated convergence, using $\log(1+y^2)\le2y$ for $y\ge0$. For $\D(P)=1$ this contradicts $\log L(t)\sim\sqrt t$. The example has finite absolute moments of every order strictly below one.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{p44:spectral}]\pf{spectral}
One entry $x$ of $P^{-1}$ is not integral. Compression cannot increase the trace of a singular projection above any positive threshold, by the dimension formula as in Lemma~\ref{p44:pass}. Multiplicativity and Theorem~\ref{p44:moment} give
\[
       \D(P^*P+tI)=\D(P)^2\D(I+t|P^{-1}|^2)\ge L(t).
\]
Put $F(s)=\mathcal T(1_{(0,s]}(|P|))$. The logarithm on the left equals
\[
             \int_0^\infty F(s)\frac{2t}{s(s^2+t)}\,ds ,
\]
by integration of $\log(1+t/s^2)$. If $F(s)\le C s$ near zero the integral is at most $\pi C\sqrt t+O(t)$, proving the limsup. For $P=1-g$, $F(s)=2\arcsin(s/2)/\pi$ near zero.

For free groups the Cauchy transform of $P^*P$ is algebraic by the trace theorem of Sauer \cite{b44-sau}, applied to the geometric resolvent series. Away from finitely many real points the upper boundary value is analytic and its negative imaginary part divided by $\pi$ gives the density by Stieltjes inversion. At zero a convergent Puiseux expansion gives either a gap or a first nonzero power in the density on the right. The gap is excluded and the power is integrable. Integration to $s^2$ proves existence of the stated limit, allowing infinity. The Novikov--Shubin invariant here uses the singular variable $s$.
\end{proof}

\begin{corollary}\label{p44:ring}
Let $\mathcal R$ be the subring of the affiliated algebra generated by $\Z G$ and all entries of inverses of integral matrices of determinant one. Then $\mathcal R\cap L^1=\Z G$. Every unitary matrix over $\mathcal R$ is a permutation matrix with signed group elements in its nonzero positions.
\end{corollary}
\begin{proof}\pf{ring}
Every generator has the form $cP^{-1}b$ with integral data and $\D(P)=1$. Direct sums represent sums. For products use the upper right corner of the inverse of
\[
            \begin{pmatrix}P_1&-b_1c_2\\0&P_2\end{pmatrix},
\]
whose determinant is one. Apply Theorem~\ref{p44:moment}. Finally a unitary row has sum of squared coefficient norms one by taking the trace. Integrality forces a single signed term. The column argument finishes the proof.
\end{proof}

\begin{corollary}\label{p44:tail}
Suppose $x$ in \eqref{p44:data} is not integral and $\D(P)=1$. Then
\[
          \limsup_{R\to\infty}R\,\tau(1_{(R,\infty)}(|x|))\ge1/\pi .
\]
For free groups the tail is asymptotic to $cR^{-p}$ for some positive $c$ and rational $0<p\le1$. If $p=1$ then $c\ge1/\pi$. In particular every element of $\mathcal R$ in any Lorentz space $L^{1,q}$ with $0<q<\infty$ is integral.
\end{corollary}
\begin{proof}\pf{tail}
Apply the integral argument of Theorem~\ref{p44:spectral} with $F(s)=\tau(1_{[1/s,\infty)}(|x|))$. Open or closed endpoints give the same upper limit by changing the threshold by a factor arbitrarily close to one. For the Lorentz assertion a decreasing tail $H(R)$ with $\int_0^\infty (RH(R))^q\,dR/R<\infty$ satisfies $RH(R)\to0$, by integration on $[R/2,R]$.

In the free case we allow unbounded $x$. For $a,t,u>0$ put $S=e^*e+tq^*q$ in the notation of \eqref{p44:reg}. The function
\[
        f(a,t,u)=\tau\big(e(aR^*R+S+uI)^{-1}e^*\big)
\]
is algebraic in the three parameters. To recall the power series argument of \cite{b44-sau}, expand at $u=\infty$. Each term in a matrix entry of $aR^*R+S$ is an edge between matrix indices labelled by a group word, weighted by its coefficient times $-1/u$. Subdivide it into single letters with the weight on the first edge and unit weights thereafter, using private intermediate vertices. Use an identity step for an empty word. In the Cayley tree let $F_i$ be the matrix of returns to a vertex avoiding its neighbour in direction $i$. With step matrices $M_j$ and identity steps $M_0$, the first return decomposition gives
\[
          F_i=I+M_0F_i+\sum_{j\ne i} M_j F_{j^{-1}}M_{j^{-1}} F_i .
\]
Allow all letters at the root. The last original diagonal entry of the root return matrix divided by $u$ gives $f$. This finite polynomial system is nonsingular at $1/u=0$. Indeed the zero-cost edges there are acyclic, so after topological ordering their matrices are strictly upper triangular and the return matrices upper triangular. Each term of the derivative of the nonconstant right side acts by a strictly upper triangular left factor and an upper triangular right factor, hence that derivative is nilpotent. The algebraic implicit function theorem gives algebraicity over $\mathbb Q(a,t,1/u)$. The identity extends to positive parameters by analyticity.

Let $a\to\infty$ first. With $Y=S+uI$ factor the inverse by $Y^{-1/2}$ on both sides. The middle factor tends strongly to the kernel projection of $RY^{-1/2}$. Thus the inverse tends to $U(U^*YU)^{-1}U^*$ for any isometry $U$ onto $\ker R$, by projecting onto the range of $Y^{1/2}U$. Take
\[
             F=\binom{-P^{-1}b}{1},\qquad U=F(F^*F)^{-1/2}.
\]
Its range is correct by the rank of $R$. Since $eF=1$ and $qF=x$, the compression by $e$ becomes $(1+t x^*x+u F^*F)^{-1}$ in the affiliated algebra. As $u\downarrow0$ this tends in measure to $(1+t x^*x)^{-1}$ by continuity of the algebra operations and inversion at invertible elements, and in trace by boundedness.

At each limit retain the highest power of $a$ and then the lowest power of $u$ in a nonzero polynomial relation after clearing denominators. The resulting nonzero relation proves algebraicity of $\tau((1+t x^*x)^{-1})$. Thus the Cauchy transform of $(1+x^*x)^{-1}$ is algebraic too, by a fractional linear change of variable. As in Theorem~\ref{p44:spectral}, inversion and the Puiseux expansion at zero give a first positive rational power for the mass there. There is no atom at zero, and the limsup excludes a gap. Substitution of $(1+R^2)^{-1}$ gives the assertion.
\end{proof}
\section{Two weights and the next gap}\label{p44:sec5}

Call $\pm g$ a signed group element and $\pm g\pm h$ with $g\ne h$ a signed binomial. In the following lemma $P'$ is the exchanged completion of Section~I.3.

\begin{lemma}\label{p44:gap}
If $x$ is nonzero and neither a signed group element, a signed binomial nor the inverse of a signed binomial, then
\begin{equation}\label{p44:pair}
 \max\{H(1/3,2/3),H(2/3,1/3)\}\ge61/45,\qquad
                  H(1/2,1/2)\ge17/12.
\end{equation}
\end{lemma}
\begin{proof}\pf{gap}
First work in an amenable bi-ordered group. We can assume $\D(P),\D(P')<2$, since the lower bound by the weighted sum of their squares suffices otherwise. The initial series coefficient of $x$ and the initial coefficient of its inverse are thus reciprocal nonzero integers by Lemma~\ref{p44:volume}. Multiply the second output by a signed group element on the left to normalize the series to
\[
                            1+a h+\cdots,\qquad h>1.
\]
All coefficients we use are among the first finitely many, so they are integers. Write $s=2/3$ or $1/2$ and estimate the cost at weights $1-s,s$. For $v$ in Lemma~\ref{p44:volume} the coefficient at $1$ costs one and that at $h$ costs at least $s(1-s)a^2$ by minimization in $v_h$. We may assume $a=\pm1$.

There must be another term $d_0 k$, $k>h$. If $k=h^2$ and $d_0>0$, exchange the outputs, which interchanges the weights. The inverse series begins $1-a h+(1-d_0)h^2$. Thus the first further term either lies beyond $h^2$ or has negative coefficient there. The inverse binomial exception guarantees that a further term exists. Relabel the resulting series as above.

If $k$ is not a power of $h$, retain in addition the term $(1-s)|v_{h^{-1}k}|^2$ and the cost at $k$. The latter is at least $s(1-s)|d_0+a v_{h^{-1}k}|^2$. These indices are distinct from $1,h$ and each other. Minimization gives at least
\[
                  1+s(1-s)+s(1-s)/(1+s),
\]
which is $61/45$ or $17/12$, respectively.

Otherwise write $k=h^{l+1}$, $l\ge1$, and $v_j=(-a)^j v_{h^j}$, $d=(-a)^{l+1}d_0$. Put
\[
        \lambda=\frac{1+s+\sqrt{1+2s-3s^2}}2,\qquad r=s/\lambda .
\]
The cost on the powers through $h^l$ is
\begin{align*}
  1+\sum_{j=1}^l\left((1-s)|v_j|^2+s|v_j-v_{j-1}|^2\right)
  &=\lambda+\lambda\sum_{j=1}^l|v_j-rv_{j-1}|^2
                                    -(\lambda-1)|v_l|^2 .
\end{align*}
The square sum with its factor is at least $A|v_l-b_0|^2$ with $A=\lambda(1-r^2)$ and $b_0=r^l$ by Cauchy--Schwarz. Add the minimum at $k$, which is $B|d-v_l|^2$ for $B=s(1-s)$. Minimizing in $v_l$ leaves
\[
       \lambda+A b_0^2+B d^2-
                  \frac{(A b_0+B d)^2}{A+B-\lambda+1}.
\]
For both weights $A>\lambda-1>B$, so this is concave in $b_0$ and strictly convex in $d$. On $0\le b_0\le r^2$ its minimum over nonzero integers $d$ occurs at $d=1$ since $A r^2<A-\lambda+1$. For $l=1$ we have $d<0$, hence the minimum occurs at $d=-1$. Substitution at $(b_0,d)=(0,1),(r^2,1),(r,-1)$ gives values strictly above the respective bounds. This proves \eqref{p44:pair}.

For the separating sequence the exceptional cases cannot occur infinitely often. Apply Lemma~\ref{p44:pass} to $x$ or, using the exchanged completion, to $x^{-1}$. Their ranks stabilize by the rank argument. The two fixed weights and their maximum pass to the limit by the same lemma.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{p44:letter}]\pf{letter}
Suppose first $A$ is injective. Put $x=cA^{-1}b$. Elimination gives
\[
                    \D(A+buc)=\D(A)\D(1+u x).
\]
For completeness the $R$-diagonal determinant formula of Haagerup and Schultz \cite[Theorem 4.15]{b44-hs} gives
\begin{equation}\label{p44:rdiag}
            \D(1+ux)^2=\max_{0\le s\le1}\D(1-s+s x^*x).
\end{equation}
Indeed for $x\ne0$ its polar unitary can be absorbed into the free Haar unitary. For the spectral measure $\mu$ of $|x|$, the logarithm on the right is concave in $s$ with derivative
$\int (v^2-1)/(1-s+s v^2)\,d\mu(v)$.
At an interior critical point put $a^2=(1-s)/s$. Then
$\int (a^2+v^2)^{-1}\,d\mu(v)=1/(1+a^2)$, the defining equation for the positive parameter in that theorem at radius one. The value is $\D(a^2+x^*x)/(1+a^2)$. If $\int v^2\,d\mu\le1$ or $\int v^{-2}\,d\mu\le1$, the appropriate endpoint gives the corresponding exterior or interior formula. This includes constant modulus and the case $x=0$ is direct.

Use $P=A$, with the sign of $c$ adjusted in \eqref{p44:data}. By Lemma~\ref{p44:gap} a value below $\eta$ forces one of the exceptions. Zero and signed group elements give the factor one. For a signed binomial the scalar spectral calculation reduces to $|1-z|^2$ on the circle. The mean in \eqref{p44:rdiag} is
$(1+s+\sqrt{1+2s-3s^2})/2$
by factoring the positive trigonometric polynomial. Its maximum is $4/3$. The inverse has the same maximum by exchanging the weights, since the binomial has determinant one.

If $A$ is singular and $A+buc$ is injective, the bordered matrix
\[
                   \begin{pmatrix}A&b\\-c&u^{-1}\end{pmatrix}
\]
is injective with the same determinant. The rank of $A$ must be one less than its order by integrality of ranks. The top rows have full row rank and the first columns have full column rank. Therefore the matrix $P_0$ obtained by replacing the corner $u^{-1}$ by zero is also injective. Indeed the range of $b$ projected off the closed range of $A$ has rank one, so the last input in a kernel vector must be zero. The first columns then force the rest to vanish. The last diagonal entry of $P_0^{-1}$ is zero by the same elimination on affiliated modules. Restoring the corner has determinant factor one.

For the converse take direct sums with $1+g+u$ for $1\ne g\in G$ to realize multiplication by $\kappa$, since $g$ has infinite order. Setting $b=0$ retains every original value.
\end{proof}

\section{Rectangular matrices}\label{p44:sec6}
We recall a minor bound and give its proof. For any integral matrix $T$ over $G$ of rank $r$,
\begin{equation}\label{p44:min}
             D^+(T)^2\ge\sum_{|I|=|J|=r}\D(T_{I,J})^2.
\end{equation}
Indeed for a positive square matrix $S$ and the first coordinate projection $E$,
$\D(S+tE)\ge\D(S)+t\D(S_{\hat1,\hat1})$.
Eliminate the lower corner when $S$ is invertible. The derivative of the one-coordinate determinant $\D(R+t)$ for its Schur complement is $\D(R+t)\tau((R+t)^{-1})\ge1$. Use decreasing limits in general. Iterate on $T^*T+tI_n$, retaining the terms with $r$ columns. For each such submatrix $V$ use the same iteration on $VV^*+sI_m$, retaining $r$ rows, divide by $s^{m-r}$ and let $s\downarrow0$ to bound $\D(V^*V)$ from below. Dividing the first inequality by $t^{n-r}$ and passing to zero proves \eqref{p44:min}.

An independent set of columns means that the corresponding map is injective. Column rank defines a matroid by integer ranks and the dimension formula for projections. The rows give another one. Each column basis and row basis meet in an injective minor since the columns have full closed span in the range and projection on the chosen rows has rank $r$. Thus the product of the numbers of bases is at most $D^+(T)^2$. A unique basis leaves only zero elements outside it by basis extension.

\begin{proof}[Proof of Theorem~\ref{p44:graph}]\pf{graph}
The product is at most two. If it is one, deletion of zero rows and columns leaves an injective square and no active coordinate. Otherwise take adjoints as necessary so that there are two column bases and one row basis. Delete zeros. The two bases differ in one exchange, so the matrix is $[P\ b]$ as stated. The entries of $P^{-1}b$ are zero except at the exchange coordinate. Indeed replacing column $j$ of $P$ by $b$ gives rank $r-1$ plus the rank of that entry by elimination. The ranks of the replacement matrices are integers.

For the nonzero entry $x$ the row Gram determinant gives
\[
                 D^+(T)^2=\D(P)^2\D(1+x^*x)=2H(1/2,1/2).
\]
Lemma~\ref{p44:gap} applies. If the entry is an inverse binomial, exchange the basis and the last column. The new entry is the binomial and both basis determinants agree. Evaluating at weight $1/2$ as in \eqref{p44:rdiag} gives the two factors. Rows $[1\ \ 1]$ and $[1\ \ 1-g]$ realize them for $G$ nontrivial. The kernel equation gives the stated graph.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{p44:pencils}]\pf{pencils}
Since $\eta^2<2$, \eqref{p44:min} permits deletion of zero rows and columns to obtain an injective square, allowing the empty square. A basis change after left multiplication by $u_j^{-1}$ makes any chosen slot constant. An integral rank-one coefficient factors into an integral column and row by taking a primitive column direction. Remove the corresponding letter by Theorem~\ref{p44:letter}. Its proof gives specifically the determinant of the remaining pencil, possibly multiplied by $\kappa$, or the determinant of the constant border $P_0$ in the singular case. In either case all remaining variable coefficients retain their rank bounds. Repeat, since the determinant being tested never increases in these steps. At most one factor $\kappa$ can occur since $\kappa^2>\eta$.

One unrestricted slot leaves an integer determinant. With two, the last pencil is over a cyclic group, so its determinant is a one-variable Mahler measure by Fourier transformation. Conversely linearize any integer polynomial in $s$ by splitting products $U V$ with unit corners and off-diagonal entries $U,-V$. This preserves the determinant and uses only the constant and $s$ slots. Direct sum with $1+s+u$ realizes the extra factor in this class. The examples $1$ and $1+s+u$ also give the first assertion.
\end{proof}

\begin{research}\label{question-1}
Which torsion-free groups satisfy the curve bound \eqref{p44:curve} for arbitrary denominators, including those of determinant greater than one? Can one replace bi-ordered approximations by the sofic hypothesis alone?
\end{research}
\begin{research}\label{question-2}
Can the coefficient restrictions in Corollary~\ref{p44:pencils} be removed? Even the interval $(1,\kappa)$ for arbitrary integral free group matrices would decide whether the source of a smaller value must already occur in the classical problem.
\end{research}
\par\endgroup

\begingroup
\piece{II}{Integrability in sofic group rings}{45}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\E}{\mathbb E}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\pf}[1]{\leavevmode\phantomsection\label{p45:proof:#1}\ignorespaces}
\newcommand{\go}[1]{\ref{p45:#1}, \hyperref[p45:proof:#1]{proof on p.~\pageref*{p45:proof:#1}}}
\newcommand{\D}{\Delta}
\newcommand{\U}{\mathbb T}
\newcommand{\Prb}{\mathbb P}
\newcommand{\rr}{\mathcal R}
\newcommand{\tr}{\operatorname{tr}}
\section{The first absolute moment}\label{p45:sec1}
Let $G$ be a countable sofic group. Write $\tau$ for the group trace of the group von Neumann algebra and $\mathcal T=\Tr\otimes\tau$ on matrices, with ordinary matrix trace. Use $L^p$ for the affiliated operators with finite trace of $|x|^p$. In particular $L^1$ refers to the absolute first moment of the singular distribution. We write
\[
                  \D(P)=\exp\mathcal T\log|P|
\]
with value zero for a kernel of positive trace. All matrix sizes are finite. In the affiliated algebra let $\rr$ be the ring generated by $\Z G$ and the entries of $P^{-1}$ for square matrices $P$ over $\Z G$ with $\D(P)=1$.

\begin{maintheorem}\label{p45:intersection}
For every countable sofic group,
\[
                         \rr\cap L^1=\Z G .
\]
More explicitly, let $P$ be a square integral group matrix with $\D(P)=1$, $c$ an integral row and $b$ an integral column. Then $\tau|cP^{-1}b|<\infty$ implies $cP^{-1}b\in\Z G$. No moment condition on the intermediate vector $P^{-1}b$ is needed.
\end{maintheorem}

For an infinite order element $g$, the operator $(1-g)^{-1}$ belongs to $\rr$ and to $L^p$ for every $0<p<1$ by the circle integral. The conclusion therefore fails at each of those exponents. For groups approximable by amenable bi-ordered groups, Theorem~\ref{p44:moment} gives the sharper lower bound
\[
        \D(1+t x^*x)\ge(2+t+\sqrt{t^2+4t})/2
       \qquad(x\in\rr\setminus\Z G).
\]
The argument below requires neither an ordering nor an integer-rank hypothesis.

\begin{corollary}\label{p45:inverse}
If $\D(P)=1$ and $P^{-1}\in L^1$, then $P$ is invertible over $\Z G$. In particular this holds if $\mathcal T(1_{(0,t]}(|P|))=O(t^{1+\epsilon})$ at zero for any $\epsilon>0$. Every contraction in $\rr$ is zero or a signed group element. Every unitary matrix over $\rr$ is a permutation matrix with signed group elements in its nonzero positions.
\end{corollary}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[>=Stealth,font=\small,thick]
\draw[fill=MidnightBlue!5,draw=MidnightBlue] (0,0) rectangle (3.3,1.8);
\foreach \a/\b in {.35/.5,.95/1.3,1.4/.65,2.2/1.45,2.62/.32,2.97/1.12}
 \fill[MidnightBlue] (\a,\b) circle (2pt);
\node[below,align=center] at (1.65,-.10) {Residues of $X_N\xi$\\at most $|\det B_N|$};
\draw[->] (3.45,.9)--(4.31,.9);
\begin{scope}[shift={(6.24,.9)},rotate=19]
\draw[draw=teal,fill=teal!7] (0,0) ellipse (1.86 and .45);
\foreach \x in {-1.5,-.9,-.3,.3,.9,1.5}
 \draw[MidnightBlue,thin] (\x,0) circle (.48);
\end{scope}
\node[below,align=center] at (6.24,-.10) {Large axes of $X_N-F_N$\\cost $\sum_j\log(2+8s_j/\delta)$};
\draw[->] (8.28,.9)--(9.13,.9);
\draw[MidnightBlue] (10.4,.9) circle (.84);
\fill[BrickRed] (11.24,.9) circle (2.5pt);
\fill[teal] (9.77,1.46) circle (2.5pt);
\draw[BrickRed,<->] (11.17,.94)--(9.87,1.43);
\node[below,align=center] at (10.4,-.10) {A single input\\changes a phase};
\end{tikzpicture}
\caption{The integer matrix $B_N$ represents the denominator. Encoding a residue and a point in an ellipsoid estimates the convolution $F_N\xi$ modulo one. A noninteger Fourier coefficient separates two conditional means on the circle. Each independent input then costs a positive amount of information.}\label{p45:picture}
\end{figure}

\begin{center}
\small\renewcommand{\arraystretch}{1.17}
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.32\linewidth}>{\raggedright\arraybackslash}X@{}}
\toprule
\textbf{Subject}&\textbf{Result and proof}\\\midrule
Integrable quotients&Theorem~\go{intersection} and Corollaries~\go{inverse}, \go{edge} and \go{lifts}.\\
Convolution modulo one&Theorem~\go{information} bounds the information in all the outputs.\\
Finite matrices&Lemma~\go{axes} accounts for small singular values of the denominator.\\
Sparse input&Proposition~\go{coefficient} detects one Fourier coefficient at a time.\\
\bottomrule
\end{tabularx}
\end{center}
\smallskip

Hayes \cite{b45-hay} identifies the logarithmic determinant with the entropy of an algebraic action under injectivity. The square summable convolution used below is related to the maps in \cite{b45-hom}. We work directly with the scalar response $cP^{-1}b$. The action associated to $P$ need not give a square summable lift of that response via $P^{-1}b$.

\section{Information in the output}\label{p45:sec2}
Let $P$ be injective, $x=cP^{-1}b$ as above, this time allowing $\D(P)>1$. For $x\in L^2$ write $x_g=\tau(g^{-1}x)$, real since conjugation of the coefficients fixes the data. Let $(\xi_h)_{h\in G}$ be independent identically distributed integer variables of mean zero and finite support. Put
\[
          Y_h=\sum_g x_g\xi_{g^{-1}h}\pmod1 ,
\]
using $L^2$ convergence before reducing modulo one. Write $I$ for mutual information with natural logarithms. For an independent family of uniform $[0,1]$ variables $(U_h)$ let $\mathcal P$ consist of all priorities $U_h$ and all symbols $\xi_h$ with $U_h<U_1$. The group identity is $1$.

\begin{maintheorem}\label{p45:information}
Under these hypotheses
\[
       I(\xi_1;Y)\ \le\ I(\xi_1;Y\mid\mathcal P)
                           \ \le\ \log\D(P).
\]
The entire output process is observed. In particular if the symbol at the identity is determined by the outputs and the earlier symbols, its Shannon entropy is at most $\log\D(P)$.
\end{maintheorem}

\paragraph{Example.}
For $G=\Z$, take $P=m$ an integer at least two, $b=c=1$. The output is the input divided by $m$ modulo one. For odd $m$ use the uniform input on the $m$ consecutive integers centred at zero. The observed symbol determines the input and both bounds are equalities.

\section{What the denominator pays for}\label{p45:sec3}
By soficity there are permutations $\sigma_N(g)$ of $N$ points along a sequence of sizes tending to infinity, with the multiplication laws valid on a fraction tending to one for each pair and distinct group elements acting differently on a fraction tending to one. Take $\sigma_N(1)=I$. We also use $\sigma_N(g)$ for its permutation matrix with $\sigma_N(g)e_i=e_{\sigma_N(g)i}$. Extend linearly to group polynomials. Every fixed collection converges jointly in $*$-moments in the normalized site trace by the fixed point test. Their operator norms are uniformly bounded by the sums of coefficient norms.

Take a maximal nonsingular minor of the integral matrix $\sigma_N(P)$. Complete its rows and columns to an invertible matrix $B_N$ of the original size by zeroing the other entries and inserting an identity between the unused coordinates. The modification has rank $o(N)$ by injectivity of $P$ and weak convergence of the singular laws. Thus $B_N$ remain uniformly bounded, have the same moment limit, and $|\det B_N|\ge1$. This proves $\D(P)\ge1$ by upper semicontinuity of the spectral logarithm.

For a fixed real group polynomial $f$ set
\[
 X_N=\sigma_N(c)B_N^{-1}\sigma_N(b),\qquad F_N=\sigma_N(f),
                    \qquad R_N=X_N-F_N .
\]
The residues of $X_N$ on integer vectors modulo $\Z^N$ have cardinality at most $|\det B_N|$ by factoring through $\Z^{mN}/B_N\Z^{mN}$, with $m$ the order of $P$.

\begin{lemma}\label{p45:axes}
Let $\nu$ denote the singular law of $x-f$. For every $\delta>0$ and $A>0$,
\begin{multline}
 \limsup_N\frac1N\left(\log|\det B_N|+
      \sum_{s_j(R_N)>\delta}\log(2+A s_j(R_N)/\delta)\right)\\
 \le\log\D(P)+\int_{[\delta,\infty)}\log(2+A s/\delta)\,d\nu(s).
 \label{p45:cost}
\end{multline}
\end{lemma}
\begin{proof}\pf{axes}
The singular laws of $R_N$ converge weakly to $\nu$. Replace the inverse by a continuous cutoff of the inverse agreeing at singular values above $\epsilon$. This gives moment convergence by polynomial approximation, and undoing the cutoff changes distribution functions by at most the trace of the singular subspace below $\epsilon$. The dimension formula gives this bound by intersection with the kernel of the change. The error vanishes in the iterated limit by injectivity.

For large $M$ the summands from $s_j(R_N)>M$ are bounded using the singular values $v_j$ of $B_N$ in increasing order and those of $R_N$ in decreasing order. The min--max inequality gives $s_j(R_N)\le C/v_j+C$, so the relevant $v_j$ are at most $2C/M$. The contribution of each term is at most $\log(C'/v_j)$ for constants depending on the fixed data and $\delta,A$. Add $\log|\det B_N|$ first. The sum of these two costs divided by $N$ is bounded above by
\[
 \frac1N\sum_j\log\max(v_j,2C/M)
  +\frac{\#\{j:v_j\le2C/M\}}{N}\log(C'M/(2C)).
\]
The first term tends to the clipped log integral for $P$, and the upper limit of the second vanishes as $M\to\infty$ by integrability of the negative logarithm of $|P|$. For the remaining singular values use weak convergence with the upper semicontinuous bounded integrand supported on $[\delta,M]$. This proves \eqref{p45:cost}. In particular a possible loss of determinant on the finite matrices is counted only once.
\end{proof}
\subsection*{An encoding at fixed accuracy}
Use independent input variables at the $N$ sites, with common law as in Theorem~\ref{p45:information} and variance $v>0$. With probability tending to one their vector has norm at most $2\sqrt{vN}$. On that event encode the residue $X_N\xi\bmod1$ and an approximation to $R_N\xi$ on its left singular directions above $\delta$. The latter vector lies in an ellipsoid with axes $2\sqrt{vN}s_j$ on those directions. A net with radius $\delta\sqrt{vN}$ needs at most
\[
                     \prod_{s_j>\delta}(2+8s_j/\delta)
\]
points by packing: disjoint half-radius balls centred at a maximal separated set lie in the ellipsoid with twice the sum of the respective axes and the half-radius. On the exceptional event send one exceptional symbol. Write $Z_N$ for the message and $\widehat Y_N$ for the reconstructed torus vector obtained by subtraction. For the exceptional symbol use zero. With distance to the nearest integer in each coordinate,
\begin{align}
 \limsup_N N^{-1}H(Z_N)
  &\le\log\D(P)+\int_{[\delta,\infty)}\log(2+8s/\delta)\,d\nu(s),\label{p45:cap}\\
 \limsup_N N^{-1}\E\|\widehat Y_N-F_N\xi\|_{\U^N}^2
  &\le9\delta^2 v .\label{p45:err}
\end{align}
Indeed the omitted directions cost at most $2\delta\sqrt{vN}$ in norm. The exceptional event has bounded squared error per coordinate and probability tending to zero.

\begin{proof}[Proof of Theorem~\ref{p45:information}]\pf{information}
Assume positive variance. Fix finite $A,B\subset G$ for output and past input sites, with $1\notin B$. Order the sites by independent continuous uniform priorities. For a fixed order write $\xi_{<i}$ for all predecessors, $B_i$ for the predecessors among $\sigma_N(h)i$, $h\in B$, and $\widehat Y_{A,i}$ for the reconstructed output window at $\sigma_N(h)i$, $h\in A$. Independence and data processing give
\[
 I(\xi;Z_N)=\sum_i I(\xi_i;Z_N,\xi_{<i})
           \ge\sum_i I(\xi_i;\widehat Y_{A,i},\xi_{B_i}).
\]
Average over orders and a uniform root $i$. The root and order are independent of its input, so the left side divided by $N$ still bounds the information after retaining only the window, the relative order on $B\cup\{1\}$ and the earlier symbols in $B$. This holds also for any coarsening. The proportion of roots with a collision between distinct required sites tends to zero.

Let $\delta$ decrease to zero and choose finite real polynomials $f$ with $\|x-f\|_2=o(\delta)$ by truncating Fourier coefficients. The integral in \eqref{p45:cap} tends to zero since $\log(2+8s/\delta)\le C s^2/\delta^2$ for $s\ge\delta$. At fixed $f$ the output window of $F_N$ and the chosen input symbols have the limiting law of the corresponding group convolution by the multiplication and separation properties. By \eqref{p45:err} the reconstructed window differs by a quantity tending to zero in probability in the iterated limit. The group convolutions converge to $Y$ in mean square before reduction modulo one. Lower semicontinuity of mutual information under weak convergence, equivalently its supremum over finite continuity partitions, gives the bound for the indicated finite observation.

Increase the windows to the group. The order observations together with the revealed earlier symbols give the same information about $\xi_1$ as the priorities and the earlier symbols. Indeed on any finite window the conditional input and output law depends on priorities only through which symbols are revealed. One may also retain all the numerical priorities on each finite window in the preceding argument. The information increases to $I(\xi_1;Y,\mathcal P)$ by approximation of finite partitions. Independence of the root symbol from $\mathcal P$ proves both inequalities.
\end{proof}

\section{Detecting a single coefficient}\label{p45:sec4}
We need a bound that persists when the variance of the output of a truncated convolution grows. Write $a_+=\max(a,0)$.

\begin{proposition}\label{p45:coefficient}
For any real group polynomial $f$, $g\in G$, $0<p\le1/4$ and $\delta>0$, with $\nu$ as in Lemma~\ref{p45:axes},
\begin{align}
 \frac p8\left(2|\sin(\pi f_g)|e^{-4\pi^2p\|f\|_2^2}
                  -64\delta\right)_+^2
 \ \le\ \log\D(P)+\int_{[\delta,\infty)}
                   \log(2+8s/\delta)\,d\nu(s).
 \label{p45:detect}
\end{align}
\end{proposition}
\begin{proof}\pf{coefficient}
Choose input probabilities $1-p,p/2,p/2$ at $0,1,-1$. The variance is $p$. For site $i$ observe the output at $\sigma_N(g)i$ by its unit circle character. For all but $o(N)$ sites the absolute difference of the two conditional character means for $\xi_i=1$ and $\xi_i=0$, before reconstruction, is
\[
       2|\sin(\pi f_g)|\prod_{h\ne g}
                    (1-p+p\cos(2\pi f_h)).
\]
Distinct input sites in the finite sum follow from soficity. Use $\log(1-z)\ge-2z$ for $0\le z\le1/2$ to obtain the lower bound in parentheses in \eqref{p45:detect} before the error term. By \eqref{p45:err} and the $2\pi$ Lipschitz bound for the character, the root mean square over sites of the change of the two conditional means taken in difference has upper limit at most
\[
         6\pi\delta\sqrt p\big(\sqrt{2/p}+1/\sqrt{1-p}\big)
                    \le 64\delta .
\]

Let $m_1,m_0$ denote the reconstructed conditional means at any site. Pinsker's inequality for the conditional message laws versus the unconditional law bounds the information about that symbol below by $p|m_1-m_0|^2/8$. Indeed the relative entropy is at least half the squared difference of the corresponding means of a function of modulus at most one. Weight the two terms by $p/2$ and $1-p$ and minimize over the unconditional mean. Sum over sites, using independence of inputs to bound the sum by $H(Z_N)$. The triangle inequality in root mean square and \eqref{p45:cap} give the result.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{p45:intersection}]\pf{intersection}
Every element of $\rr$ has the form $cP^{-1}b$ with $\D(P)=1$. Direct sums give addition. For multiplication use
\[
 (c_1,0)
 \begin{pmatrix}P_1&-b_1c_2\\0&P_2\end{pmatrix}^{-1}
 \binom{0}{b_2}
 =(c_1P_1^{-1}b_1)(c_2P_2^{-1}b_2).
\] This matrix denominator still has determinant one by triangular multiplicativity, or by elimination in the algebra of operators with integrable positive logarithm \cite{b44-hs}.

Suppose $x\in L^1$ and write $x_T=x1_{[0,T]}(|x|)$,
$M(T)=\|x_T\|_2^2$. Complex conjugation in the group basis fixes the integral blocks and commutes with the affiliated inverse and the spectral cut of $|x|$. Thus $x_T$ has real Fourier coefficients. Approximate it in $L^2$ by finite real Fourier sums $f$. Then $\|f\|_2^2\to M(T)$ and $f_g\to\tau(g^{-1}x_T)$. The singular laws of $x-f$ converge to that of $x-x_T$ by convergence in measure, and their first moments are bounded by $\|x-x_T\|_1+o(1)$. The logarithmic tails are uniformly integrable because $\log(2+8s/\delta)=o(s)$ at fixed $\delta$. Therefore the upper limit of the integral in \eqref{p45:detect}, for $T>\delta$, is at most
\[
                  R_\delta(T)=\int_{(T,\infty)}
                             \log(2+8s/\delta)\,d\nu_{|x|}(s).
\]

If $x_g=\tau(g^{-1}x)$ is not an integer, fix $\delta>0$ sufficiently small in terms of its distance from the integers. Since $x_T\to x$ in $L^1$, the preceding coefficient converges to $x_g$. Take $p=1/(4(1+M(T)))$. The exponential in \eqref{p45:detect} is at least $e^{-\pi^2}$ in the limit. Since $\log\D(P)=0$, we obtain
\[
                 (1+M(T)) R_\delta(T)\ge c>0
                 \qquad\text{for all sufficiently large }T .
\]
This contradicts integrability. Indeed $R_\delta(2^k)\le C_\delta k 2^{-k}\|x\|_1$ for $k$ large, while
\[
          \sum_{k\ge1}2^{-k}M(2^k)
          =\int s^2\sum_{\substack{k\ge1\\2^k\ge s}}2^{-k}
                    \,d\nu_{|x|}(s)\ \le\ 2\|x\|_1 .
\]
Indeed the coefficient test would give $2^{-k}(1+M(2^k))\ge c_\delta/k$ for every large $k$, contradicting this summability.

Thus all the coefficients are integers. They vanish at infinity by $L^1$ approximation by finite group polynomials, using the same truncations. Only finitely many are nonzero. These coefficients determine $x$ since the group algebra is weak star dense and $x$ defines a normal functional. This proves the theorem.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{p45:inverse}]\pf{inverse}
Each entry of the inverse lies in $L^1$ by compression. Apply Theorem~\ref{p45:intersection}. The spectral condition implies integrability by summing on dyadic intervals. A contraction has squared $L^2$ norm at most one, so its integral coefficients leave room for at most one signed term. Apply the same trace count to each row and column of a unitary matrix.
\end{proof}

\section{Graphs and lifts}\label{p45:sec5}
We give two consequences of the first moment threshold. Let $D^+(T)$ denote the exponential of the log integral over the nonzero singular values only. A coordinate of a projection is active when the corresponding diagonal entry is neither zero nor the identity.

\begin{corollary}\label{p45:edge}
Let $T$ be a rectangular integral matrix over a countable sofic group. Suppose all its submatrices have integer von Neumann rank. If $D^+(T)=\sqrt2$ and either its kernel or its closed range projection has an active coordinate, then up to adjoint, permutations and zero rows and columns, $T$ consists of an injective square $P$ of determinant one and one additional column equal to a column of $P$ multiplied on the right by a signed group element.
\end{corollary}
\begin{proof}\pf{edge}
Write $r$ for the rank. The sum of squared determinants of the square minors of order $r$ is at most $D^+(T)^2$ by the minor inequality in Section~\ref{p44:sec6}. The proof there uses only positivity and the dimension formula. Every injective minor has determinant at least one by the finite minor argument above. The independent sets of columns form a matroid by the dimension formula and integrality of rank, and likewise for the rows. Every pair of bases gives an injective minor, since the chosen columns have full closed range in the range of $T$ and the chosen rows distinguish that range. A unique basis leaves only zero elements outside it. Hence activity forces two bases on one side and one on the other.

Taking adjoints as needed and deleting zeros gives $[P\ b]$ with both basis determinants one. Exactly one entry $v$ of $P^{-1}b$ is nonzero. Indeed replacement at a coordinate has rank $r-1$ plus the rank of this entry by elimination, and the latter rank is zero or one. For the exchange coordinate $\D(v)=1$ by multiplicativity. The row Gram determinant gives $\D(1+vv^*)=2$. Equality in Jensen's inequality for $\log(1+e^s)$ with $s=\log(vv^*)$ makes $v$ unitary. Theorem~\ref{p45:intersection} makes it integral, so it is a signed group element. Conversely such an extra column gives the stated determinant and activity.
\end{proof}

\begin{corollary}\label{p45:lifts}
For $\D(P)=1$ the compact group of torus configurations $y$ satisfying $Py=0\bmod1$ has no nonzero configuration with square summable distances to zero.
\end{corollary}
\begin{proof}\pf{lifts}
Lift coordinatewise to the interval $[-1/2,1/2)$. The real lift $\xi$ is square summable. Then $b=P\xi$ is integer valued and square summable, hence finitely supported. Identifying square summable vectors with tracial $L^2$ columns gives $\xi=P^{-1}b$. Theorem~\ref{p45:intersection} makes every entry integral, so $y=0$.
\end{proof}

\begin{research}\label{question-3}
Does every $x\in\rr\setminus\Z G$ satisfy $\D(1+t x^*x)\ge (2+t+\sqrt{t^2+4t})/2$ for all $t>0$ when $G$ is torsion-free and sofic? This would give a sharp quantitative form of the first moment obstruction.
\end{research}
\par\endgroup

\begingroup
\piece{III}{Rank-one decompositions and descent to Mahler measure}{41}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\E}{\mathbb E}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\pf}[1]{\leavevmode\phantomsection\label{p41:proof:#1}\ignorespaces}
\newcommand{\go}[1]{\ref{p41:#1}, \hyperref[p41:proof:#1]{proof on p.~\pageref*{p41:proof:#1}}}
\newcommand{\D}{\Delta}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\F}{\mathbb F}
\newcommand{\Q}{\mathbb Q}
\newcommand{\kk}{\kappa}
\newcommand{\tr}{\mathcal T}
\newcommand{\vol}{\operatorname{vol}}
\newcommand{\LL}{\mathcal L}
\newcommand{\FF}{\mathbb F}
\section{Splitting a coefficient}\label{p41:sec1}

For a tuple $A=(A_1,\ldots,A_q)$ of square complex matrices of order $m$ write
\[
            L_A=\sum_i A_i u_i,\qquad D(A)=\D(L_A),
\]
where the $u_i$ are distinct free generators and $\log\D(T)=\tr\log|T|$ uses ordinary matrix trace times the group trace. A kernel of positive dimension gives determinant zero. One letter can be set equal to one by right multiplication by its inverse and a free change of basis.

\begin{maintheorem}\label{p41:split}
There are decompositions
\[
             A_i=\sum_{j=1}^{\rank A_i} B_{ij},\qquad \rank B_{ij}=1 ,
\]
such that the following holds for every choice of partitions $\mathcal P_i$ of the summand indices. With a distinct free generator $v_{i,E}$ for each part,
\begin{equation}\label{p41:part}
        \D\left(\sum_i\sum_{E\in\mathcal P_i}
                      \Big(\sum_{j\in E} B_{ij}\Big)v_{i,E}\right)=D(A).
\end{equation}
The summands can be real for real data and algebraic for algebraic data.
\end{maintheorem}

This splits any selection of coefficients while leaving the others intact. It determines one logarithmic integral. A change in the joint distribution of the letters can change other spectral quantities. The distinction is particularly important in finite permutation approximations.

Write $M(P)=\exp\int_0^1\log|P(e^{2\pi i t})|\,dt$ and $\kk=2/\sqrt3$. Two arithmetic results describe what one can infer after splitting.

\begin{maintheorem}\label{p41:descend}
Let $T$ be a square matrix over $\Z\F$, for a free group $\F$. Suppose that after adjoining identity blocks it can be reduced over $\C\F$ to block triangular form with diagonal entries or blocks which reduce to products of nonzero constants, group elements and nonzero Laurent polynomials in individual nonidentity group words. Here reductions may use elementary row and column additions, constant invertible changes, permutations and multiplication of a row or column by a group element. Then
\[
                         \D(T)=M(P),\qquad 0\ne P\in\Z[z].
\]
The words need not belong to a common cyclic group. The intermediate coefficients can be arbitrary complex numbers.
\end{maintheorem}

In the statement, reduction of a diagonal block to scalar factors permits further triangular decomposition by the same operations. This also covers a product of square matrices each admitting such a reduction. The conclusion contains every classical value by taking a single generator.

\begin{maintheorem}\label{p41:gap}
Let $B_j$ be complex rank-one square matrices of the same order. Suppose the commuting polynomial $\det(\sum_j X_j B_j)$ has integer coefficients up to a single phase. Then
\[
               0<D(B)<\kk\quad\Longrightarrow\quad D(B)=1.
\]
The threshold is attained by $1+u+v$ in two free generators.
\end{maintheorem}

Thus an integral pencil with a value in $(1,\kk)$ has a nonintegral scalar coefficient, even after a common phase change, in \emph{every} complete splitting preserving its determinant. A second restriction applies if the value is outside the classical Mahler spectrum. The graph of every such splitting must have a branching strongly connected component, as made precise in Corollary~\ref{p41:obstruction}. The unrestricted problem of L\"uck \cite[Problem 3.3]{b44-luck} includes the classical gap problem. Ben Aribi \cite[Theorem 2.3 and Corollary 2.5]{b44-ba} computed the three-term value.

\begin{center}
\small\renewcommand{\arraystretch}{1.14}
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.29\linewidth}>{\raggedright\arraybackslash}X@{}}
\toprule
\textbf{Subject}&\textbf{Result and proof}\\\midrule
Arbitrary ranks&Theorem~\go{split}. Lemma~\go{resolve} splits at positive scale. Lemma~\go{proper} controls the limit.\\
Complex reduction&Theorem~\go{descend} uses the simple cycles of Lemma~\go{lifts}.\\
Integer scalar determinants&Theorem~\go{gap} and Lemma~\go{branch}. Corollaries~\go{obstruction} and \go{blocks} treat repeated letters.\\
\bottomrule
\end{tabularx}
\end{center}
\begin{figure}[ht]
\centering
\begin{tikzpicture}[>=Stealth,font=\small,thick]
\foreach \j in {1,2,3,4,5}{
 \node[draw=MidnightBlue,fill=MidnightBlue!5,circle,inner sep=1.7pt] (y\j) at (0,3.3-.62*\j) {$y_{\j}$};
 \node[draw=teal,fill=teal!5,circle,inner sep=1.7pt] (x\j) at (3.9,3.3-.62*\j) {$x_{\j}$};}
\foreach \i/\j in {1/1,1/2,2/1,2/2,3/2,3/3,3/4,4/1,4/4,5/3,5/5}{\draw[->,black!60] (y\i)--(x\j);}
\draw[dashed,BrickRed] (-.5,1.74)--(4.4,1.74);
\node[anchor=west] at (4.55,2.37) {$y_k\le c\ \Longrightarrow\ x_j\le c$};
\node[anchor=west,align=left] at (4.55,.87) {Two columns map\\into two rows.};
\end{tikzpicture}
\caption{The two ordered lists in Lemma~\ref{p41:proper}. Arrows record nonzero entries of the limiting coefficients before scaling. A cut between distinct levels exhibits a pair of proper subspaces of equal dimension.}\label{p41:level}
\end{figure}

\section{A decomposition at positive scale}\label{p41:sec2}

For $t>0$ there are positive definite matrices
\[
 X_i^{-1}=tI+\sum_{k\ne i} A_k Y_k A_k^*,\qquad
 Y_i^{-1}=tI+\sum_{k\ne i} A_k^* X_k A_k .
\]
Let $X,Y$ use the full sums in the respective equations. Set
\[
 P_i=X^{1/2} A_iY_i A_i^*X^{1/2},\qquad
 Q_i=Y^{1/2} A_i^*X_i A_iY^{1/2}.
\]
Then
\begin{equation}\label{p41:regular}
        \D(t^2I+L_A^*L_A)=
                \frac{\prod_i\det(I-P_i)}{\det X\det Y}.
\end{equation}
The self-adjoint dilation of $L_A$ with zero diagonal acts on a bipartite tree. Deleting one edge of colour $i$ gives the diagonal blocks $X_i,Y_i$ of the inverse of $tI$ plus $i$ times the dilation on the two branches, with the latter $i$ the imaginary unit. Schur elimination gives the equations. Two positive solutions within a common factor $c>1$ of each other in both orders are within a strictly smaller factor after substitution, proving uniqueness. To check \eqref{p41:regular}, use
\[
 \det(I-P_i)=\det(I+X_i A_iY_i A_i^*)^{-1}.
\]
For fixed $X_i$ the two contributions to the coefficient of $dY_i$ are
\[
 \Tr(A_i^*X A_i\,dY_i)
 -\Tr\!\left(A_i^*(I+X_i A_iY_i A_i^*)^{-1}X_i A_i\,dY_i\right)=0 .
\]
Interchange $X_i,Y_i$ and adjoint $A_i$ for the other coefficient. The explicit derivative $\Tr X+\Tr Y$ agrees with the derivative on the left by the full resolvent. Both sides are asymptotic to $t^{2m}$.

\begin{lemma}\label{p41:resolve}
At each $t>0$ the decompositions in Theorem~\ref{p41:split} can be chosen to preserve \eqref{p41:regular} and the full matrices $X,Y$ simultaneously for all the partitions.
\end{lemma}
\begin{proof}\pf{resolve}
Take a singular value decomposition
\[
        X_i^{1/2}A_iY_i^{1/2}=\sum_j \sigma_j a_j b_j^*,
               \qquad p_j=\frac{\sigma_j^2}{1+\sigma_j^2}
\]
using the positive singular values only. Suppress the index $i$. The vectors
\[
     e_j=\sqrt{1+\sigma_j^2}\,X^{1/2}X_i^{-1/2}a_j,\qquad
     f_j=\sqrt{1+\sigma_j^2}\,Y^{1/2}Y_i^{-1/2}b_j
\]
form two orthonormal systems by the inverse formulas. Consequently
\[
 P_i=\sum_j p_j e_j e_j^*,\quad Q_i=\sum_j p_j f_j f_j^*,\quad
 X^{1/2} A_iY^{1/2}=\sum_j\sqrt{p_j(1-p_j)}\,e_j f_j^* .
\]
Define $B_{ij}$ by undoing the two outside factors on each summand of the last sum.

For a part $E$ let $P_E,Q_E$ retain the summands indexed by $E$ and write $B_E=\sum_{j\in E}B_{ij}$. Use as branch matrices
\[
         X_E=X^{1/2}(I-P_E)^{-1}X^{1/2},\qquad
         Y_E=Y^{1/2}(I-Q_E)^{-1}Y^{1/2}.
\]
Then $X^{1/2} B_EY_E B_E^* X^{1/2}=P_E$ and the corresponding identity on the other side gives $Q_E$. Summing verifies the full equations and omitting one part verifies its branch equations. Orthogonality gives $\prod_{E\in\mathcal P_i}\det(I-P_E)=\det(I-P_i)$. This proves the lemma.
\end{proof}
\section{A fixed decomposition at zero}\label{p41:sec3}

For a subspace $V$ put $A(V)=\sum_i A_i V$. Work over the real field for real data and the complex field otherwise. Call the dimension condition strict if $A$ spans the target on the whole space and $\dim A(V)>\dim V$ whenever $0<\dim V<m$.

\begin{lemma}\label{p41:proper}
Under the strict condition, if $S_n,R_n$ have determinant modulus one and all $S_n A_i R_n^{-1}$ stay bounded, then $S_n,R_n$ and their inverses stay bounded.
\end{lemma}
\begin{proof}\pf{proper}
Use singular value decompositions and pass to limiting orthonormal bases for the intermediate matrices. If the largest absolute log singular value diverges along a subsequence, divide all log singular values by it and pass to limits $x_j$ on the left and $y_k$ on the right, using $R_n$ before inversion. Both lists have sum zero and some entry has modulus one. Any nonzero entry $(j,k)$ of any limiting coefficient requires $x_j\le y_k$. The subspace on columns with $y_k\le c$ therefore maps into the rows with $x_j\le c$. For every real $c$ the latter count dominates the former. Equal sums force the two sorted lists to agree. A proper nonempty level set would contradict strictness. Thus both lists are identically zero.
\end{proof}

\begin{lemma}\label{p41:averaging}
For $q\ge2$, let $P_i\ge0$ be matrices of order $m$ with $\sum_i P_i\le I$ and $P_i<I$. Then
\[
 \mathcal R(P)=\frac{\det(I-\sum_i P_i^2)}{\prod_i\det(I-P_i)}
                     \le (1-1/q)^{-m(q-1)}.
\]
If $q>2$, every sequence approaching the upper bound satisfies $P_i\to I/q$ for each $i$.
\end{lemma}
\begin{proof}\pf{averaging}
Consider two entries $P_1=B+D$, $P_2=B-D$ after renumbering. Replace $D$ by $\theta D$, $0\le\theta\le1$, leaving all other entries fixed. Write
\[
            Y=I-B,\qquad M=I-2B^2-\sum_{j>2}P_j^2.
\]
These matrices are positive definite. Indeed $\sum P_i^2\le (\max_i\|P_i\|)\sum P_i<I$. The comparison that permits noncommuting entries is
\begin{equation}\label{p41:square}
                2Y^2-M=(I-2B)^2+\sum_{j>2}P_j^2\ge0 .
\end{equation}
Relative to $\theta=0$, the numerator of $\mathcal R$ is multiplied by $\det(I-\theta^2 K)$ and the denominator by $\det(I-\theta^2 J^2)$, where
\[
              K=2D M^{-1}D,\qquad J=Y^{-1/2}D Y^{-1/2}.
\]
Both $K,J^2$ have spectrum in $[0,1)$. For every positive integer $a$,
\[
   \Tr K^a\ge\Tr (D Y^{-2}D)^a
                     \ge\sum_j|\lambda_j(Y^{-1}D)|^{2a}
                     =\Tr J^{2a}.
\]
The first inequality follows by inverting \eqref{p41:square} and ordering eigenvalues. For the second, triangularize $Y^{-1}D$ unitarily and apply scalar convexity to the diagonal of its squared modulus, whose entries dominate the squared diagonal entries of the triangular matrix. Thus every coefficient of $\theta^{2a}$ in the change of $\log\mathcal R$ is nonpositive. Partial averaging can only increase the ratio. If $I-2B$ is invertible and $D\ne0$, the first trace comparison is strict already at $a=1$.

Iterate pairwise averaging to reach the common value $S/q$, $S=\sum P_i$. For example replace $D$ by $D/2$ once for each pair in a fixed cycle and repeat. Each cycle strictly contracts the sum of squared deviations on the zero-sum space, by compactness of its unit sphere and the equality case of a single step. In an eigenvalue $s$ of $S$, the final ratio is
\[
                       (1-s^2/q)(1-s/q)^{-q}.
\]
This increases strictly up to $s=1$ by differentiation. The estimate follows.

For the limiting assertion take a convergent subsequence in the closed matrix interval. Its sum must be $I$. If the limit is nonconstant, apply a fixed finite number of the cycles just described to bring it arbitrarily close to the constant tuple. It is still nonconstant since the partial averages are invertible linear maps on tuples. For $q>2$ all entries are now strictly below $I$ and $I-2B$ is invertible for each pair. The transformed limit therefore has strictly smaller ratio than the upper bound by one more averaging step on an unequal pair. Continuity at the transformed limit and monotonicity contradict the assumed convergence. This argument allows the original limit to have an eigenvalue one.
\end{proof}

\begin{lemma}\label{p41:capacity}
For $\Phi_A(Z)=\sum_i A_iZA_i^*$ put
$\operatorname{cap}(A)=\inf_{Z>0}\det\Phi_A(Z)/\det Z$. Then
\[
 D(A)^2\le\operatorname{cap}(A)\le e^mD(A)^2,\qquad
 \inf_{|\det S|=|\det R|=1}\sum_i\|SA_iR^{-1}\|_{\rm HS}^2
 =m\operatorname{cap}(A)^{1/m}.
\]
$D$ is continuous in all coefficients, and $D(A)=0$ implies a kernel of positive trace.
\end{lemma}
\begin{proof}\pf{capacity}
Condition $L_A ZL_A^*$ onto constant matrices. Jensen's inequality for the
trace of the logarithm, first with a positive scalar regularization, gives
$2\log D(A)+\log\det Z\le\log\det\Phi_A(Z)$.
For the reverse inequality add a zero entry if $q=1$.
The singular vectors in Lemma~\ref{p41:resolve} give
\begin{align*}
 X^{1/2}\Phi_A(Y)X^{1/2}&=\sum_i P_i(I-P_i)\le I-\sum_i P_i^2,\\
 \frac{\det\Phi_A(Y)}{\det Y}
 &\le\mathcal R(P)\D(t^2I+L_A^*L_A)\le e^m\D(t^2I+L_A^*L_A)
\end{align*}
by \eqref{p41:regular} and Lemma~\ref{p41:averaging}. Let $t\downarrow0$.
For $Z=R^{-1}R^{-*}$ of determinant one the squared norm sum is
$\Tr(S\Phi_A(Z)S^*)$. Its infimum is $m\det\Phi_A(Z)^{1/m}$ by scalar
normalization of the inverse square root, or by a limit when singular.
Real data admit the same estimate with real changes, since the test $Y$ is real.

If $\dim A(V)<\dim V$, restriction to $V$ gives positive kernel dimension.
Otherwise the union of the entry supports in every pair of orthonormal bases
has a perfect matching by Hall's theorem. The maximum over matchings of
$\prod_j\max_i|(U A_i W)_{j,\sigma(j)}|$ is positive for every unitary pair
$U,W$. Compactness bounds this maximum away from zero uniformly, also for
nearby tuples. Diagonal determinant-one scalings preserve each product.
Singular value decomposition now bounds the infimum of the squared norm
away from zero, so $D$ is positive on a closed ball about $A$.

On this ball the branch equations with positive solutions define continuous
semialgebraic functions for $t>0$ by uniqueness and the resolvent formula.
By compactness and monotone convergence of continuous functions to zero,
\[
 \max_{B\text{ in the ball}}t\Tr Y_B(t)
 =\max_B\tr\frac{t^2}{t^2+L_B^*L_B}\longrightarrow0 .
\]
The maximum is semialgebraic by quantifier elimination. Its Puiseux expansion
bounds it by $C t^\gamma$ for some $\gamma>0$. Integration gives
\[
 0\le\log\D(t^2 I+L_B^*L_B)-2\log D(B)
   =2\int_0^t s\Tr Y_B(s)\,\frac{ds}{s}\le2Ct^\gamma/\gamma .
\]
This proves continuity at positive values. At zero use upper semicontinuity
by decreasing regularization.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{p41:split}]\pf{split}
Assume first the strict condition. Let $B(t)$ be the full split from Lemma~\ref{p41:resolve}. It has the same fixed number of entries for every $t$. For $0<t\le1$ its determinant is bounded by
\[
          D(B(t))^2\le\D(t^2 I+L_A^*L_A)\le C.
\]
Use Lemma~\ref{p41:capacity}, in its norm form
\[
           \inf_{S,R}\ \sum_j\|S B_j R^{-1}\|_{\rm HS}^2
                       \le m e\, D(B)^{2/m},
\]
where both determinants have modulus one. For real coefficients the same bound uses real changes. Indeed in the proof of that bound the positive matrices $X,Y$ are real by uniqueness. The capacity test at this $Y$ first normalizes it to determinant one, then normalizes the output by its positive square root. Here the output is invertible since the ranges span the target. Thus one may bound all the transformed summands uniformly. Their sums give bounded transformed $A_i$. Lemma~\ref{p41:proper} now bounds the summands themselves.

Take a common subsequential limit as $t\downarrow0$. Each limit summand has rank at most one and the original ranks force equality. For every partition the determinants with regularization $t^2$ tend to the determinant squared of the limiting partition. Indeed $D$ is continuous in the coefficient matrices by Lemma~\ref{p41:capacity}. This gives the lower bound by dropping the regularization. For the upper bound first replace $t$ by any larger fixed positive number, use norm continuity and then let that number decrease to zero. Apply Lemma~\ref{p41:resolve}.

If $\dim A(V)<\dim V$ for some $V$, choose for each $A_i$ a basis of its image beginning with a basis of $A_i V$. Split along these coordinates. Each summand maps $V$ into $A(V)$, so every partition has a kernel of positive trace dimension. In the remaining case outside strictness there are proper nonzero $V,W$ with $A(V)=W$ of the same dimension. In adapted orthonormal bases the matrices have the shape
\[
                           \begin{pmatrix}a_i&b_i\\0&d_i\end{pmatrix}.
\]
Apply induction to the diagonal tuples. Each has the subspace dimension inequality by restriction or passage to the quotient. We describe how to lift both decompositions with the precise number of terms.

Drop $i$ and let $P$ project onto the image of $a$, $Q$ onto the orthogonal complement of $\ker d$. Split the corner $b$ into
\[
                Pb,\qquad (I-P)bQ,\qquad (I-P)b(I-Q).
\]
Extend the rows of the rank-one summands of $a$ to carry $Pb$, using that their columns form a basis of $\operatorname{im} a$. Extend the columns of the summands of $d$ to carry the middle term by its row space. Split the last term entirely in the corner. The number used is $\rank a+\rank d+\rank((I-P)b(I-Q))$, equal to the original rank by elimination. Every partition induces partitions on both diagonals. The determinant of a triangular block matrix is the product on the diagonal, by elimination in the affiliated algebra for positive determinants. At a singular diagonal block the first kernel or the last cokernel forces singularity, since square free pencils of determinant zero have a kernel by Lemma~\ref{p41:capacity}. This finishes the induction.

All choices at algebraic input can be made algebraic. The equations and the determinant limit \eqref{p41:regular} are first-order over real closed fields. Apply transfer to the finite list of partition identities and rank constraints, using real and imaginary parts.
\end{proof}

The proof also explains the need to control the changes of basis. The matrices $X^{-1/2}$ and $Y^{-1/2}$ used separately need not stay bounded at zero.
\section{Recovering integer data from complex cycles}\label{p41:sec4}

Call a nonempty cyclically reduced word a root word here if it is not a proper power. We identify such words up to cyclic permutation and inversion. A word need not be a member of any free basis to be a root word.

\begin{lemma}\label{p41:lifts}
Fix finitely many distinct root words in a finite alphabet. For every prime $p$ there is a finite $p$-group quotient $Q$ of the free group such that the paths of each word $w$ repeated up to its order in $Q$ are simple cycles in the labelled Cayley graph. The signed edge count vectors of these cycles are primitive integer vectors. Distinct cycles give nonproportional vectors, counting a path once per orbit of right multiplication by $w$.
\end{lemma}
\begin{proof}\pf{lifts}
If $a,b$ are different proper prefixes of $w$, including the empty prefix among the possibilities, then $ab^{-1}$ does not commute with $w$. Indeed the centralizer is $\langle w\rangle$, since an element commuting with $w$ translates its axis in the Cayley tree and the shortest positive translation generates the centralizer. For $a$ shorter than $b$, the word $ab^{-1}$ is conjugate to the inverse of the intervening segment, of length less than $|w|$. A nontrivial power of $w$ has cyclic length at least $|w|$.

Keep these finitely many commutators and all $w$ nontrivial in a finite $p$-group. For a direct construction send generator $j$ to $1+X_j$ in noncommuting series over $\mathbb F_p$ truncated at sufficiently large degree. The units with constant term one form a finite $p$-group. In each syllable of exponent $n\ne0$ the first nonconstant term has degree $p^{v_p(n)}$ and nonzero coefficient. The product of these terms in a reduced sequence of syllables cannot cancel. Omitting a syllable gives fewer runs of variables.

A repeated vertex at different prefix positions would put $ab^{-1}$ into the cyclic subgroup generated by $w$ in $Q$. A repeat at the same position occurs first at the order of $w$. Thus the cycles are simple. Their vectors have entries in $\{0,1,-1\}$ and the oriented support recovers the cyclic path. Proportionality would give the same cyclic word up to reversal. Its shortest period recovers the root word and the starting positions for a given orientation and spelling differ by whole periods, hence belong to the same orbit. Edges are counted separately for each generator and starting vertex.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{p41:descend}]\pf{descend}
Restrict to the finite alphabet used in the reduction. Factor scalar Laurent polynomials over $\C$ and take cyclic roots of the words. Move monomial factors into the group factors and reverse a word orientation when necessary, adjusting constants. On substituting any invertible matrices $X_j$ of order $n$ for the letters, the ordinary determinant identity has form
\begin{equation}\label{p41:test}
       \det T(X)=c^n\prod_j(\det X_j)^{b_j}
                       \prod_w\det P_w(w(X)),\qquad
       P_w(z)=\prod_{\lambda\in L_w}(1-\lambda z).
\end{equation}
Here $c\ne0$, the $b_j$ are integers, the multisets $L_w$ have nonzero complex entries and the root words are distinct. Block exchanges have sign a fixed sign to the power $n$ since $n^2\equiv n$ modulo two. The same reduction in the group algebra gives
\begin{equation}\label{p41:value}
                            \D(T)=|c|\prod_w M(P_w).
\end{equation}
Indeed each nonidentity word is Haar, each nonzero scalar factor has positive determinant and its inverse has integrable positive logarithm. Affiliated elimination and multiplicativity \cite[Propositions 2.5 and 2.6]{b44-hs} apply throughout. A triangular shear has determinant one by conjugacy to its square.

Use the regular action of Lemma~\ref{p41:lifts} for $X_j$ and weight every generator arrow by its own commuting indeterminate. The left side of \eqref{p41:test} is an integer Laurent polynomial. On the right, after removing a signed Laurent monomial, we obtain
\begin{equation}\label{p41:laurent}
                 c^n\prod_w\prod_O\prod_{\lambda\in L_w}
                               (1-\lambda^{k_w} Z_O),
\end{equation}
where $n=|Q|$, $k_w$ is the order of $w$ and $O$ runs over the $n/k_w$ orbits. The Laurent monomial $Z_O$ records the signed edge counts. The formula follows by taking the cyclic determinant on each orbit.

Each binomial in \eqref{p41:laurent} is irreducible over $\C$ in the Laurent ring. Complete the primitive vector to a lattice basis and it becomes a linear polynomial in one variable. Binomials from different orbits are nonassociate by Lemma~\ref{p41:lifts}. It follows that each multiset $\{\lambda^{k_w}:\lambda\in L_w\}$ is algebraic and invariant under Galois conjugation. In detail, apply an automorphism of $\C$ fixing $\Q$ to the factorization. The exponent vector is fixed and the constant term normalizes the factor uniquely. Each parameter has finite orbit, hence is algebraic, since a transcendental element can be moved to infinitely many values by changing a transcendence basis. This proves algebraicity of all the original parameters as well.

Now choose $p$ larger than the orders of all roots of unity occurring as ratios of distinct elements in the finite union of the multisets and all their conjugates. Raising to any power of $p$ is injective on this union. The preceding invariance proves $P_w\in\Q[z]$. Formula \eqref{p41:laurent} also shows that $c^n$ is rational for every such prime. Two distinct primes give coprime orders, so $c\in\Q$.

Let $d_w$ be the least positive integer with $d_w P_w$ integral. At a rational prime $\ell$ the maximum $\ell$-adic coefficient norm of $P_w$ is $|d_w|_\ell^{-1}$. This norm is multiplicative on Laurent polynomials, by reduction modulo the maximal ideal after scaling. Extend it to a splitting field. The norm of the factors for $w$ in \eqref{p41:laurent} is
\[
    \left(\prod_{\lambda\in L_w}\max(1,|\lambda|_\ell)^{k_w}
                        \right)^{n/k_w}=|d_w|_\ell^{-n}.
\]
Integrality therefore gives $|c/\prod_w d_w|_\ell\le1$ for every $\ell$. The rational number $c/\prod_w d_w$ is an integer. In \eqref{p41:value} take the integer polynomial
\[
                    P(z)=\frac{c}{\prod_w d_w}\prod_w(d_w P_w(z)).
\]
\end{proof}
\section{A test involving only the commuting determinant}\label{p41:sec5}

For a complex matrix $K$ draw an arrow $i\to j$ at each nonzero entry. Call a strongly connected component branching if it is neither a singleton without a loop nor a single directed cycle.

Let $h(p)=-p\log p-(1-p)\log(1-p)$, with $0\log0=0$. Set
$D_v=\diag(e^{v_j})$ and
\[
 f(u,v)=\log\det\begin{pmatrix}D_u&iM\\iM^*&D_v\end{pmatrix}.
\]
\begin{lemma}\label{p41:stable}
For a square matrix $M$, any $q\in[0,1]^{\operatorname{ord} M}$ and
independent uniform circle variables $\omega_j$,
\[
 \log\E|\det(\diag(\omega)-M)|^2
 \ge\inf_{u,v}\{f(u,v)-q\cdot(u+v)\}-\sum_j h(q_j).
\]
\end{lemma}
\begin{proof}\pf{stable}
The exponential of $f$ is a polynomial in $X_e=e^{u_e},Y_e=e^{v_e}$. The coefficient of $X_I Y_J$ is $|\det M_{I^c,J^c}|^2$ when $|I|=|J|$, and zero otherwise. Reciprocate all $Y$ and multiply by $\prod Y_e$. The new polynomial is real stable. When all variables are in the upper half-plane, negating the lower block row gives a matrix with positive definite imaginary part, since the off-diagonal blocks are adjoints. Identify $X_e=Y_e$ and extract degree one for each pair. This preserves stability or gives zero, by differentiation and specialization. The final answer is the sum with $I=J$, which is the second moment by orthogonality of the phase monomials.

At one step a slice at positive values of the other variables has form $A+BX+CY+EXY$ with $AE\le BC$ by stability. For $0\le q\le1$,
\[
 \inf_{X,Y>0}\frac{A+BX+CY+EXY}{X^qY^{1-q}}
             \le e^{2h(q)} B^q C^{1-q}
             \le e^{h(q)}(B+C).
\]
Indeed optimizing the common scale leaves $BX+CY+2\sqrt{AEXY}$ in the numerator, bounded by $(\sqrt{BX}+\sqrt{CY})^2$. Now optimize the ratio and use weighted arithmetic and geometric means. Zero entries follow by limits or direct minimization. Iteration with exponents $q_e,1-q_e$ gives the lower bound
\[
       \inf_{u,v}\big(f(u,v)-q\cdot(u+v)\big)-\sum_e h(q_e)
\]
for the log second moment.
\end{proof}

\begin{lemma}\label{p41:branch}
Suppose all principal minors of $K$ are in $\{0,1,-1\}$. If its graph has a branching component and $\pi$ is diagonal with independent free generators, then $\D(\pi-K)\ge\kk$.
\end{lemma}
\begin{proof}\pf{branch}
For a probability law on nonzero square minors $K_{I,J}$, including the empty minor, require $\Pr(j\in I)=\Pr(j\in J)=p_j$. We claim
\begin{equation}\label{p41:entropy}
  2\log\D(\pi-K)\ge H(I,J)-\sum_j h(p_j)+
                       2\E\log|\det K_{I,J}|.
\end{equation}
Here $H$ is Shannon entropy. On regular quotients of the free group of
increasing girth let $P$ be the block diagonal permutation of the letters
of $\pi$, and set $M=(K\otimes I_N)P^{-1}$. Draw $(I,J)$ independently at
the $N$ sites, then permute the chosen columns accordingly. The resulting
minor has absolute determinant $\prod_v|\det K_{I_v,J_v}|$, entropy
$NH(I,J)$ and row and column inclusion probabilities $p_j$ by type.
The squared minor expansion in Lemma~\ref{p41:stable} and the log sum inequality
with this law give, for $q_{j,v}=1-p_j$,
\[
 f(u,v)-q\cdot(u+v)\ge N H(I,J)+2N\E\log|\det K_{I,J}|.
\]
Here $v$ in $f$ denotes the vector of column weights. Uniformly in the phases
all fixed $*$-moments of $\diag(\omega)P-K\otimes I_N$ converge to those of
$\pi-K$, since only freely trivial words close and their phases cancel.
Approximate $\log\max(\epsilon,x)$ on the common singular value interval
by polynomials in $x^2$. Hence
\[
 \limsup_N N^{-1}\log\E|\det(\diag(\omega)-M)|^2
 \le 2\tr\log\max(\epsilon,|\pi-K|).
\]
Send $\epsilon$ to zero to obtain \eqref{p41:entropy}. The empty minor gives
$\D(\pi-K)\ge1$ for arbitrary $K$.

We reduce to two mutually joined vertices with a loop or two intersecting
two-cycles on three loopless vertices. The operations are restriction to a
principal submatrix, elimination of a loop by Schur complement, and
contraction of an edge $i\to j$, $i\ne j$, alone in its row and column.
Restriction preserves the test by leaving out the other indices. Loop elimination keeps that index in both sets. Its pivot has modulus one and the resulting principal minors are still $0,1,-1$.

For contraction put $a=K_{ij}$, delete row $i$ and column $j$, pair row $j$ with column $i$, and multiply the surviving row $j$ by $a$. Principal minors containing the new index are old principal minors up to sign by expansion. To lift a law undo this row scaling and independently include row $i$ and column $j$ together with probability $p$ equal to the new marginal. The first operation costs $p\log|a|$ in the expected log modulus, and the second restores it. The entropy gain $h(p)$ cancels the additional marginal cost. Scaling a surviving row by a nonzero number does not affect the graph reduction.

In the two-vertex case the product of the off-diagonal entries is a nonzero integer, being the difference of a product of diagonal entries and a principal minor. With both loops give mass $1/3$ to the empty minor and $1/6$ to each entry. With one loop give that entry $1/3$ and give $1/6$ to each off-diagonal entry, the full minor and the empty minor. The log weight is nonnegative. The entropy difference in both cases is
\[
                       h(2/3)+(4/3)\log 2-2h(1/3)=\log(4/3).
\]
In the three-vertex case choose independently in each direction between centre and leaves, uniformly among no edge and the two possible edges. Two chosen entries give the product up to sign because the central diagonal is zero. Each opposite pair has product of modulus one by its principal minor. The mean log weight is zero and the entropy difference is $2\log3-3h(1/3)=\log(4/3)$.

Contraction preserves strong connectivity and branching, since it removes one arrow and one vertex, with the excess of arrows over vertices positive. Suppose a smallest counterexample to the reduction exists. It is strongly connected and every proper induced strongly connected subgraph is a cycle or a singleton. No edge can be contracted. If it has a loop at $v$, every simple cycle of length at least two through $v$ visits every vertex. Fix such a cycle, numbered from $v$. Every further nonloop edge must go backwards among the remaining vertices. A forward shortcut or an extra edge incident to $v$ would shorten the cycle through $v$. Each backward edge defines an interval cycle on the remaining path. These intervals, including singletons for other loops, are disjoint since intersecting ones would give proper branching. On an interval of length at least two vertices the first forward edge can be contracted. Hence we have only the long cycle and loops. If $v$ is the only loop, contract an edge away from $v$. If another loop occurs, take the Schur complement at $v$. For order at least three this joins the predecessor to the successor at a previously zero entry and keeps the other loop. The smaller matrix still branches, a contradiction.

In the loopless case choose a shortest cycle $C$ of length $g$. It has no chords and is proper. A shortest excursion leaving $C$ and returning to it uses all remaining vertices, since the union is strongly connected and branches. Write its outside path as $v_1,\ldots,v_k$. All edges out of $C$ go to $v_1$, all edges into $C$ come from $v_k$, and the path has no forward shortcut. For $k\ge2$ a backward edge on this path creates a cycle. Every choice $u\to v_1$, $v_k\to w$ with $u,w\in C$ gives a second cycle meeting it, using the segment from $w$ to $u$ on $C$. Hence that segment must contain all of $C$. Thus $w$ is the successor of $u$ for every choice, and any other edge on $C$ can be contracted. Without a backward edge, contract $v_1\to v_2$.

For $k=1$ the segment from $w$ to $u$ has length at least $g-2$. If $g\ge3$ this means $u$ is one of the two predecessors of $w$. Either the possible $u$ or the possible $w$ form a singleton, since distinct two-predecessor sets intersect in at most one vertex. The possible $u$ together with the immediate predecessors of possible $w$ occupy at most two vertices. Any edge of $C$ starting elsewhere can be contracted. For $g=2$ either we have the three-vertex test, or the outside vertex has just one entrance and exit at distinct vertices of $C$. In the latter case the opposite edge of $C$ can be contracted.

\end{proof}

For a complete splitting write $B_j=b_j c_j$ with a column and a row. If $D(B)>0$ there is a common basis $S$ of the columns and rows. Indeed otherwise matroid intersection gives a subset of indices whose column rank plus the complementary row rank is less than $m$. The common kernel of the complementary rows maps into a space of strictly smaller dimension. Put
\[
 d_S=\det[b_j]_{j\in S}\det[c_j]_{j\in S}
\]
with the second matrix formed by stacking the rows in the same order. These are the coefficients of the commuting determinant. Normalize the basis columns and rows to coordinate vectors by left and right changes. Write $U,V$ for the other columns and rows after normalization and set
\begin{equation}\label{p41:graph}
          K=\begin{pmatrix}0& U\\-V&0\end{pmatrix}.
\end{equation}
With basis letters on the first diagonal and inverse remaining letters on the second, Schur elimination gives $D(B)=|d_S|\D(\pi-K)$. Each nonempty nonzero principal minor is, up to sign, $d_{S'}/d_S$ by exchanging equal numbers of basis and remaining indices. The same elimination is valid if we identify any of the letters with one another, using the original letter before inversion.

\begin{proof}[Proof of Theorem~\ref{p41:gap}]\pf{gap}
For each common basis, the empty-minor bound following \eqref{p41:entropy} gives $|d_S|\le D(B)$. Under the hypotheses each nonzero $d_S$ therefore has modulus one and the ratios are signed units. Lemma~\ref{p41:branch} excludes branching. Triangularize by components. Each directed cycle has product of modulus one, by its principal minor. Eliminating around it gives a unitary factor times $1-\lambda w$ with $|\lambda|=1$ and $w$ a nontrivial word because the letters are independent. Its determinant equals one. Singleton blocks without loops have determinant one as well. The example in \cite{b44-ba} proves sharpness.
\end{proof}

\begin{corollary}\label{p41:obstruction}
If an integral pencil has positive determinant outside the set of one-variable integer Mahler measures, then for every rank-one splitting of its coefficients admitting a common basis, the graph \eqref{p41:graph} branches for every choice of that basis. If the determinant is also below $\kk$, every splitting from Theorem~\ref{p41:split} has a scalar determinant whose coefficients cannot all be integral after a common phase change.
\end{corollary}
\begin{proof}\pf{obstruction}
In the absence of branching use \eqref{p41:graph} with the original letters identified. Each cycle now gives a scalar $1-\lambda w$ with arbitrary complex $\lambda$. If $w=1$ the scalar is nonzero by the positive determinant assumption. Elimination uses only group pivots before the last scalar. Apply Theorem~\ref{p41:descend}. The remaining assertion is Theorem~\ref{p41:gap}.
\end{proof}

\begin{corollary}\label{p41:blocks}
Partition the row and column coordinates into blocks, with possibly different partitions on the two sides. In each integral coefficient assume at most one nonzero block in each block row and column. If these nonzero blocks have rank one except in at most two coefficient matrices, the positive values below $\sqrt{61/45}$ belong to
\[
                     \mathcal M\ \cup\ \kk\mathcal M ,
\]
where $\mathcal M$ is the set of one-variable integer Mahler measures. With at most one exceptional matrix the only possibilities there are $1,\kk$. The number of coefficients of large rank is unrestricted.
\end{corollary}
\begin{proof}\pf{blocks}
All branch matrices are block diagonal. Indeed the equations preserve the block diagonals, as seen by cutting the tree at a finite depth with inverse $t^{-1}I$ at the leaves and taking the strong resolvent limit at fixed $t>0$. In Lemma~\ref{p41:resolve} use a separate singular value decomposition in each nonzero block. In a nonexceptional coefficient the summands are exactly the given blocks for every $t$. Keep each exceptional coefficient intact. Thus \eqref{p41:regular} has the same value for this fixed partition at every $t$.
Let $t\downarrow0$. Each new rank-one integral coefficient factors as $b c$
over the integers by choosing a primitive column direction.

Set one exceptional letter equal to the identity by right multiplication and
a change of free basis. If there is none, take a rank-one letter instead.
Apply Theorem~\ref{p44:letter} successively to the other
rank-one letters. Its proof replaces $A+buc$ by $A$ up to a factor $1$ or
$\kappa$ when $A$ is injective, and otherwise by
$\left(\begin{smallmatrix}A&b\\-c&0\end{smallmatrix}\right)$ without a factor.
In either case the other variable coefficients retain their ranks. Every
positive integral determinant is at least one by the approximation argument
in Part~I. Since $\kappa^2> \sqrt{61/45}$, at most one factor $\kappa$
occurs. The remaining pencil is constant or has one letter. Its determinant
is an absolute integer in the former case and, by Fourier transformation
on the cyclic subgroup,
\[
 \exp\int_0^1\log|\det(A_0+e^{2\pi it}A_1)|\,dt
\]
in the latter. The constant case applies with at most one exception.
\end{proof}

\begin{research}\label{question-4}
Does every integral pencil with $1<D(A)<\kk$ admit a reduction over $\C\F$ as in Theorem~\ref{p41:descend}?
\end{research}
\par\endgroup

\par\Needspace{7\baselineskip}

\end{document}